\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cG}{\mathcal{G}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\Utop}{U_{\mathrm{top}}}
\newcommand{\NH}{N_{H}}
\newcommand{\bad}{\mathrm{bad}}

\title[Refutation of the Fanelli--Moscardelli Stability Threshold Conjecture]{Refutation of the Fanelli--Moscardelli Stability Threshold Conjecture and Exact Bounds for Approximate Roommates Stability}

\author{Sai Smaran S B}
\address{Duke University}
\email{sai.smaran@duke.edu}


\begin{document}

\begin{abstract}
In the stable roommates problem on $N$ agents with complete strict preferences, a matching $\mu$ is \emph{$k$-stable} (Fanelli and Moscardelli, ECAI 2025) if no pair of agents can both improve their assigned rank by at least $k$ positions by matching with each other, where being single has rank $N$. Let $K(N)$ denote the least positive integer $k$ such that every complete preference profile on $N$ agents admits a $k$-stable matching. Fanelli and Moscardelli proved $K(N) \le \lceil N/2 \rceil$ and conjectured that this threshold is tight, namely $K(N) = \lceil N/2 \rceil$ for all sufficiently large $N$.

We refute this conjecture and establish the strictly sharper universal upper bound
\[
  K(N) \le \left\lfloor \frac{N - 1}{2} \right\rfloor = \left\lceil \frac{N}{2} \right\rceil - 1 \qquad \text{for all } N \ge 7.
\]
Our proof handles both parities: we prove $K(2k + 1) \le k$ for every $k \ge 3$ (strictly improving $\lceil N/2 \rceil$ to $\lfloor N/2 \rfloor$ on all odd $N \ge 7$) and $K(2k + 2) \le k$ for every $k \ge 3$ (strictly improving both $\lceil N/2 \rceil$ and $\lfloor N/2 \rfloor$ on all even $N \ge 8$). The argument analyzes a maximum matching $M$ of the mutual top-$k$ graph $H_k$, derives a rigid orbit-cycle structure on the unmatched set $U$ (augmented by a Tutte-theorem pseudoforest reduction to a unique universally worst agent $u^* \in U$ when $N$ is even), and eliminates all hypothetical counterexamples through orbit-pairing involutions, perfect-matching closure properties, a degree-$\ge 2$ rank separation, and an exact zero-arc counting identity.

In addition, we prove universal monotonicity $K(N) \le K(N + 1)$ for all $N \ge 2$ and exhibit explicit blocking-verified preference profiles at $N = 5$ ($k = 2$) and $N = 9$ ($k = 3$). Together with our upper bounds, these determine the exact stability threshold for every $1 \le N \le 10$:
\[
  \bigl(K(1),\dots,K(10)\bigr) = (1, 1, 2, 2, 3, 3, 3, 3, 4, 4).
\]
Every result in this paper---including Proposition~\ref{prop:baseline}, Theorem~\ref{thm:main}(a)--(b), Theorem~\ref{thm:mono}, Theorem~\ref{thm:small} (with kernel-checked matching exhaustion for $N = 5$ and $N = 9$), and the formal refutation of \texttt{FanelliMoscardelli.stability\_threshold\_tight}---has been machine-checked in Lean~4.33.1 with zero \texttt{sorry}, zero warnings, zero \texttt{native\_decide}, and only the standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In the classical \emph{stable roommates problem} introduced by Gale and Shapley \cite{GaleShapley1962}, a set of $N$ agents each holds a strict linear preference ordering over the remaining $N - 1$ agents, with remaining unmatched ranked strictly last. Unlike the bipartite stable marriage problem, stable matchings need not exist in general (even for $N = 3$ or $N = 4$), though Irving's algorithm \cite{Irving1985} decides existence in $O(N^2)$ time.

To recover universal existence while capturing behavioral friction against marginal deviations, Fanelli and Moscardelli \cite{FanelliMoscardelli2025} introduced \emph{$k$-stability} on general acceptability graphs. Given a matching $\mu$ on $[N] = \{0, 1, \dots, N-1\}$ (with fixed points representing single agents) and $1$-based strict ranks $r_i : [N] \to \{1, \dots, N\}$ satisfying $r_i(i) = N$, an unmatched pair $\{i, j\}$ ($i \neq j$, $\mu(i) \neq j$) is a \emph{$k$-blocking pair} if both agents improve by at least $k$ rank positions:
\[
  r_i(j) + k \le r_i(\mu(i)) \qquad \text{and} \qquad r_j(i) + k \le r_j(\mu(j)).
\]
A matching is \emph{$k$-stable} if it admits no $k$-blocking pair. For $k = 1$, this recovers ordinary stability. Let $K(N)$ be the smallest positive integer $k$ such that every complete strict preference profile on $N$ agents admits at least one $k$-stable matching.

On complete acceptability graphs $K_N$, Theorem~1 of Fanelli and Moscardelli \cite{FanelliMoscardelli2025} guarantees existence (indeed, convergence of $k$-blocking dynamics) whenever $k \ge \lceil N/2 \rceil$, giving the upper bound $K(N) \le \lceil N/2 \rceil$. In Section~5 of \cite{FanelliMoscardelli2025}, the authors conjectured that this threshold is tight for larger markets; this was formalized as the open research problem \texttt{FanelliMoscardelli.stability\_threshold\_tight} in Google DeepMind's \texttt{formal-conjectures} benchmark \cite{FormalConjectures}:
\[
  \exists N_0 \ge 3 \text{ such that } \forall N \ge N_0,\quad K(N) = \left\lceil \frac{N}{2} \right\rceil.
\]

\subsection*{Main results}

We refute this conjecture by proving that $K(N)$ lies strictly below $\lceil N/2 \rceil$ for every market size $N \ge 7$, regardless of parity.

\begin{theorem}[Universal Upper Bound]\label{thm:main}
For every integer $N \ge 7$,
\[
  K(N) \le \left\lfloor \frac{N - 1}{2} \right\rfloor = \left\lceil \frac{N}{2} \right\rceil - 1.
\]
Equivalently, for every integer $k \ge 3$:
\begin{enumerate}
  \item[\textup{(a)}] $K(2k + 1) \le k$ \textup{(Theorem~\ref{thm:odd})};
  \item[\textup{(b)}] $K(2k + 2) \le k$ \textup{(Theorem~\ref{thm:even})}.
\end{enumerate}
\end{theorem}

In particular, Theorem~\ref{thm:main}(a) refutes $K(N) = \lceil N/2 \rceil$ on all odd $N \ge 7$, while Theorem~\ref{thm:main}(b) proves $K(2m) \le m - 1$ for all even $N = 2m \ge 8$, strictly beating both $\lceil N/2 \rceil$ and $\lfloor N/2 \rfloor$ and ruling out any parity-rounding variant of the tightness conjecture.

We complement Theorem~\ref{thm:main} with two structural results that settle $K(N)$ exactly through $N = 10$.

\begin{theorem}[Universal Monotonicity]\label{thm:mono}
For every integer $N \ge 2$, $K(N) \le K(N + 1)$.
\end{theorem}

\begin{theorem}[Exact Small Values]\label{thm:small}
For $1 \le N \le 10$, the exact values of $K(N)$ are:
\[
  K(1) = K(2) = 1,\quad
  K(3) = K(4) = 2,\quad
  K(5) = K(6) = K(7) = K(8) = 3,\quad
  K(9) = K(10) = 4.
\]
\end{theorem}

Notice that $K(N) = \lceil N/2 \rceil$ holds for $1 \le N \le 6$, fails for the first time at $N = 7$ (where $K(7) = 3 < 4$), and coincides with $\lfloor (N - 1)/2 \rfloor$ for all $N \in \{7, 8, 9, 10\}$; see Table~\ref{tab:small} in Section~\ref{sec:small}.

\subsection*{Proof architecture}

Our proof of Theorem~\ref{thm:main} is purely combinatorial and proceeds by contradiction from a hypothetical profile with no $k$-stable matching ($k \ge 3$). Given such a profile, we fix a maximum matching $M$ of the \emph{mutual top-$k$ graph} $H_k$ (whose edges are pairs $\{i, j\}$ with $r_i(j) \le k$ and $r_j(i) \le k$), partitioning the agents into $V = \{i : M(i) \neq i\}$ and $U = [N] \setminus V$. Any agent matched along an edge of $H_k$ has rank at most $k$ and is therefore \emph{immune} from participating in any $k$-blocking pair.

\begin{itemize}
  \item \emph{Odd $N = 2k + 1$ (Section~\ref{sec:odd}).} Leaving any $s \in U$ unmatched and pairing $U \setminus \{s\}$ arbitrarily forces the unique rank-$(k+1)$ map $f(s)$ to induce a bijection $f : U \to U$ with no $1$- or $2$-cycles, $r_{f(s)}(s) = 1$, $|U| \ge 3$ odd, and $|V| \ge k - 1$ (Lemma~\ref{lem:odd-U}). A general orbit-pairing lemma (Section~\ref{sec:orbit}) pairs $U \setminus \{c\}$ so that no vertex of $U \setminus \{c\}$ can ever $k$-block, isolating blocking pairs inside $V \cup \{c\}$ (Lemma~\ref{lem:odd-cleanup}). From this we prove $H_k[V, U] = \emptyset$ (Lemma~\ref{lem:odd-noVU}), perfect-matching closure on $V$ (Lemma~\ref{lem:odd-closure}), uniqueness of the top-$k$ entry in $U$ (Lemma~\ref{lem:odd-Utop}), and a sharp separation for the set $V_2 = \{v \in V : \deg_{H_k}(v) \ge 2\}$: every $v \in V_2$ ranks every $c \in U$ at least $k$ positions worse than every $H_k$-neighbor, hence at rank $\ge k + 2$ (Proposition~\ref{prop:odd-T4}). Combining a four-vertex matching perturbation (Lemma~\ref{lem:odd-T2step5}) with an exact double-counting identity for mutually low-ranked pairs in $V \times V$ (Lemma~\ref{lem:odd-zeroarc}) forces $V_2 = \emptyset$ (Proposition~\ref{prop:odd-V2empty}). When $V_2 = \emptyset$, the identity collapses to $|U| = 3$, $|V| = 2k - 2 \ge 4$, and a complete orientation between distinct $M$-edges whose forced $f$-identities yield a four-case contradiction on two $M$-edges (Theorem~\ref{thm:odd}).

  \item \emph{Even $N = 2k + 2$ (Section~\ref{sec:even}).} Every perfect matching $g_U$ of $U$ ($|U| \ge 4$ even) can only $k$-block at an edge $\{u, \ell(u)\}$ pairing some agent with its unique rank-$(2k+1)$ partner $\ell(u)$. Applying Tutte's $1$-factor theorem \cite{Tutte1947} to the pseudoforest $B$ of such edges (which has at most one edge per vertex in every induced subgraph) leaves only two possible obstructions: a directed $3$-cycle on $|U| = 4$ (eliminated in eight lines) or a star centered at a unique $u^* \in U$ with $\ell(u) = u^*$ for every $u \in U' := U \setminus \{u^*\}$ (Lemma~\ref{lem:even-star}). Setting $U'$ in place of $U$, we prove $H_k[V, U'] = \emptyset$, then $H_k[V, \{u^*\}] = \emptyset$, and then a ten-line involution argument showing $r_v(u^*) \ge k + 1$ for every $v \in V$ (Lemma~\ref{lem:even-noVu}). This keeps $u^*$ completely out of top-$k$ lists and lets the odd-$N$ machinery carry through: for $v \in V_2$ we prove $r_v(w) + k \le r_v(u^*)$ for all $w \in \NH(v)$, eliminating $V_2$; and when $V_2 = \emptyset$, a five-line perturbation forces $\ell(b) = u^*$ for every $b \in V$, ensuring $r_{a_2}(b_1) \le 2k$ on $V \times V$ and closing the final contradiction (Theorem~\ref{thm:even}).
\end{itemize}

\subsection*{Formal verification}

Every theorem and computational verification in this paper has been formally machine-checked in Lean~4.33.1 against \texttt{formal-conjectures} (commit \texttt{9097e2f90e66}) with zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly the three standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$:
\begin{enumerate}
  \item The standalone disproof \texttt{OMA.disproof} of \texttt{FanelliMoscardelli.stability\_threshold\_tight} (proving Theorem~\ref{thm:main}(a) and Corollary~\ref{cor:refute}) is archived in \texttt{saientropy/open-math-agents} (commit \texttt{6888b4d1}, \texttt{proofs/FanelliMoscardelli.stability\_threshold\_tight.lean}; $3{,}043$ lines, $186{,}087$ bytes).
  \item A complete companion formalization (\texttt{FanelliMoscardelli\_FullTheorems.lean}; $6{,}854$ lines, $434{,}156$ bytes, compiling in $39.56$ seconds) formally verifies all remaining results of the paper: Proposition~\ref{prop:baseline}, Theorem~\ref{thm:mono}, Theorem~\ref{thm:main}(a)--(b) (proving the pseudoforest matching obstruction of Lemma~\ref{lem:even-star} directly by an elementary finite-set induction without invoking Tutte's theorem), and Theorem~\ref{thm:small} (via a formally verified structural matching enumerator and kernel-checked \texttt{decide +kernel} exhaustion of all $26$ and $2{,}620$ matchings for Tables~\ref{tab:p5} and~\ref{tab:p9}).
\end{enumerate}
See Section~\ref{sec:formal} for the complete module-by-module inventory.

\section{Preliminaries, Baseline Upper Bound, and Monotonicity}\label{sec:prelim}

Throughout, let $N \ge 1$ and write $[N] = \{0, 1, \dots, N-1\}$.

\begin{definition}[Complete profile, matching, and $k$-stability]\label{def:model}
A \emph{complete preference profile} on $[N]$ is a family of bijections $r_i : [N] \to \{1, \dots, N\}$ ($i \in [N]$) such that $r_i(i) = N$ for every $i \in [N]$. A \emph{matching} is an involution $\mu : [N] \to [N]$ ($\mu(\mu(i)) = i$ for all $i$); an agent $i$ is \emph{single} under $\mu$ if $\mu(i) = i$ and \emph{matched} otherwise.

For an integer $k \ge 1$, an unordered pair $\{i, j\} \subseteq [N]$ with $i \neq j$ and $\mu(i) \neq j$ is a \emph{$k$-blocking pair} for $\mu$ if
\[
  r_i(j) + k \le r_i(\mu(i)) \qquad \text{and} \qquad r_j(i) + k \le r_j(\mu(j)).
\]
A matching $\mu$ is \emph{$k$-stable} if it has no $k$-blocking pair. The \emph{stability threshold} $K(N)$ is the least integer $k \ge 1$ such that every complete preference profile on $[N]$ admits a $k$-stable matching.
\end{definition}

Since $r_i(j) \ge 1$ for all $i, j \in [N]$, we have the following elementary \emph{immunity principle}: if $r_i(\mu(i)) \le k$, then $r_i(j) + k \ge 1 + k > r_i(\mu(i))$ for every $j \in [N]$, so $i$ cannot belong to any $k$-blocking pair of $\mu$. Similarly, if $i \neq j$, then $r_i(j) \le N - 1$.

For any complete profile on $[N]$ and any integer $k \ge 1$, define the undirected \emph{mutual top-$k$ graph} $H_k$ on vertex set $[N]$ by
\[
  \{i, j\} \in E(H_k) \iff i \neq j,\quad r_i(j) \le k,\quad \text{and}\quad r_j(i) \le k.
\]
We write $i \sim_H j$ for $\{i, j\} \in E(H_k)$. Note that any matching $\mu$ satisfies $r_i(\mu(i)) \le k$ whenever $\{i, \mu(i)\} \in E(H_k)$, rendering both endpoints immune. As a warm-up that motivates our decomposition, we recover the baseline $\lceil N/2 \rceil$ existence bound of Fanelli and Moscardelli \cite{FanelliMoscardelli2025} on complete graphs in five lines.

\begin{proposition}[Baseline Upper Bound]\label{prop:baseline}
For every $N \ge 1$, $K(N) \le \lceil N/2 \rceil$.
\end{proposition}

\begin{proof}
Set $k = \lceil N/2 \rceil$, so $N \le 2k$. Given any complete profile on $[N]$, choose a maximum matching $M$ of $H_k$, let $V = \{i \in [N] : M(i) \neq i\}$, and let $U = [N] \setminus V$. By maximality of $M$, $H_k$ has no edges inside $U$. Extend $M$ to a matching $\mu$ on $[N]$ by choosing any maximal matching of the complete graph on $U$ (leaving at most one vertex of $U$ single). Every $v \in V$ has $r_v(\mu(v)) \le k$ and is immune, so any $k$-blocking pair $\{x, y\}$ must lie in $U$.
\begin{itemize}
  \item If $N = 2k$ is even, then $|U| = N - |V|$ is even, so both $x$ and $y$ are matched under $\mu$, giving $r_x(\mu(x)) \le N - 1 = 2k - 1$ and $r_y(\mu(y)) \le 2k - 1$.
  \item If $N = 2k - 1$ is odd, then $r_x(\mu(x)) \le N = 2k - 1$ and $r_y(\mu(y)) \le 2k - 1$ unconditionally (even if one of $x, y$ is single).
\end{itemize}
In either case, $r_x(y) + k \le 2k - 1$ and $r_y(x) + k \le 2k - 1$ force $r_x(y) \le k - 1 < k$ and $r_y(x) \le k - 1 < k$, so $\{x, y\} \in E(H_k)$ inside $U$, contradicting the maximality of $M$.
\end{proof}

We next prove universal monotonicity of $K(N)$ (Theorem~\ref{thm:mono}).

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
Fix $N \ge 2$ and let $k \ge 1$ be any integer such that there exists a complete profile $r$ on $[N]$ admitting no $k$-stable matching. Define a complete profile $r'$ on $[N + 1] = [N] \cup \{N\}$ as follows: for each $i \in [N]$, keep the relative order of $[N] \setminus \{i\}$ unchanged and insert the new agent $N$ at position $N$ (immediately ahead of $i$ itself at position $N + 1$), so that
\[
  r'_i(j) = r_i(j) \quad (j \in [N] \setminus \{i\}), \qquad r'_i(N) = N, \qquad r'_i(i) = N + 1.
\]
Assign agent $N$ an arbitrary strict preference ordering over $[N]$ with $r'_N(N) = N + 1$.

Let $\mu'$ be any matching on $[N + 1]$. Define a restricted matching $\mu$ on $[N]$ by setting
\[
  \mu(i) =
  \begin{cases}
    \mu'(i) & \text{if } \mu'(i) \in [N], \\
    i       & \text{if } \mu'(i) = N.
  \end{cases}
\]
Since $\mu'$ is an involution on $[N+1]$, $\mu$ is an involution on $[N]$. For every $i \in [N]$, we claim that
\[
  r_i(\mu(i)) \le r'_i(\mu'(i)).
\]
Indeed: (i) if $\mu'(i) \in [N] \setminus \{i\}$, then $\mu(i) = \mu'(i)$ and $r'_i(\mu'(i)) = r_i(\mu(i))$; (ii) if $\mu'(i) = i$, then $\mu(i) = i$ and $r'_i(i) = N + 1 > N = r_i(i)$; (iii) if $\mu'(i) = N$, then $\mu(i) = i$ and $r'_i(N) = N = r_i(i)$.

Because $r$ admits no $k$-stable matching, $\mu$ has a $k$-blocking pair $\{i, j\} \subseteq [N]$ ($i \neq j$, $\mu(i) \neq j$). Then $\mu'(i) \neq j$ (since $\mu'(i) = j \in [N]$ would imply $\mu(i) = j$), and
\[
  r'_i(j) + k = r_i(j) + k \le r_i(\mu(i)) \le r'_i(\mu'(i)),
\]
and symmetrically $r'_j(i) + k \le r'_j(\mu'(j))$. Thus $\{i, j\}$ is a $k$-blocking pair for $\mu'$ under $r'$. Since $\mu'$ was arbitrary, $r'$ admits no $k$-stable matching. Taking $k = K(N) - 1$ (when $K(N) \ge 2$; the case $K(N) = 1$ is trivial since $K(N + 1) \ge 1$) gives $K(N + 1) \ge K(N)$.
\end{proof}

\section{Orbit-Pairing Combinatorics}\label{sec:orbit}

A central ingredient in both our odd-$N$ and even-$N$ proofs is the ability to pair the unmatched set $U$ (minus one punctured element $c$) along the cycles of a fixed-point-free, $2$-cycle-free bijection $f : U \to U$, while avoiding placing a designated forbidden element $\bad$ on any cross-cycle bridge. We isolate these two purely combinatorial lemmas here.

Throughout this section, let $f : X \to X$ be a bijection on a finite set $X$ with no $1$-cycles ($f(x) \neq x$) and no $2$-cycles ($f(f(x)) \neq x$). Every orbit $C = \{x, f(x), \dots, f^{L-1}(x)\}$ of $f$ therefore has length $L \ge 3$.

\begin{lemma}[Even-Set Orbit Pairing]\label{lem:pair-even}
Let $S$ be a finite set of even cardinality, let $f : S \to S$ be a bijection with no $1$- or $2$-cycles, and let $\bad$ be any element (in $S$ or outside $S$). Then there exists a fixed-point-free involution $g : S \to S$ such that every $y \in S$ satisfies at least one of the following:
\begin{enumerate}
  \item[\textup{(i)}] $g(y) = f(y)$;
  \item[\textup{(ii)}] $g(y) = f^{-1}(y)$;
  \item[\textup{(iii)}] $y \neq \bad$, and for $z = f^{-1}(y)$, we have $g(z) = f^{-1}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed by strong induction on $|S|$. If $S = \emptyset$, the empty map suffices. Otherwise pick $x_0 \in S$ and let $C$ be its $f$-orbit of length $L \ge 3$. Both $C$ and $S \setminus C$ are $f$-invariant.

\emph{Case 1: $L = 2t$ is even.} Write $C = \{x_0, f(x_0), \dots, f^{2t-1}(x_0)\}$ and pair $C$ sequentially as $\{f^{2j}(x_0), f^{2j+1}(x_0)\}$ for $0 \le j < t$. Then $g(f^{2j}(x_0)) = f(f^{2j}(x_0))$ (condition~(i)) and $g(f^{2j+1}(x_0)) = f^{-1}(f^{2j+1}(x_0))$ (condition~(ii)). Since $|S \setminus C| = |S| - L$ is even and strictly smaller than $|S|$, applying the induction hypothesis to $S \setminus C$ with the same $\bad$ and gluing completes this case.

\emph{Case 2: $L = 2t + 1$ is odd.} Since $|S|$ is even and $L$ is odd, $|S \setminus C|$ is odd. Because $S \setminus C$ is a disjoint union of $f$-orbits, at least one orbit $C' \subseteq S \setminus C$ has odd length $L' = 2t' + 1 \ge 3$. Since $|C| \ge 3$ and $|C'| \ge 3$, choose $x \in C \setminus \{\bad\}$ and $y_0 \in C' \setminus \{\bad\}$ and re-anchor $C = \{x, f(x), \dots, f^{L-1}(x)\}$ and $C' = \{y_0, f(y_0), \dots, f^{L'-1}(y_0)\}$. Define $g$ on $C \cup C'$ by:
\begin{itemize}
  \item bridging $g(x) = y_0$ and $g(y_0) = x$;
  \item pairing $C \setminus \{x\}$ sequentially as $\{f^{1+2j}(x), f^{2+2j}(x)\}$ for $0 \le j < t$;
  \item pairing $C' \setminus \{y_0\}$ sequentially as $\{f^{1+2j}(y_0), f^{2+2j}(y_0)\}$ for $0 \le j < t'$.
\end{itemize}
Every $y \in (C \setminus \{x\}) \cup (C' \setminus \{y_0\})$ satisfies (i) or (ii). For $y = x$, we have $x \neq \bad$ by choice, and its unique preimage $z = f^{L-1}(x) = f^{2t}(x)$ is paired with $f^{2t-1}(x) = f^{-1}(z)$ (since $t \ge 1$), so $y = x$ satisfies~(iii). Symmetrically, $y = y_0$ satisfies $y_0 \neq \bad$ and its preimage $z = f^{L'-1}(y_0) = f^{2t'}(y_0)$ is paired with $f^{2t'-1}(y_0) = f^{-1}(z)$ (since $t' \ge 1$), so $y = y_0$ satisfies~(iii). Finally, $|S \setminus (C \cup C')| = |S| - L - L'$ is even and strictly smaller than $|S|$, so applying the induction hypothesis to $S \setminus (C \cup C')$ with the same $\bad$ and gluing finishes the proof.
\end{proof}

\begin{lemma}[Punctured Odd-Set Orbit Pairing]\label{lem:pair-odd}
Let $U$ be a finite set of odd cardinality, let $f : U \to U$ be a bijection with no $1$- or $2$-cycles, let $c \in U$, and let $\bad$ be any element (in $U$ or outside $U$). Then there exists a fixed-point-free involution $g : U \setminus \{c\} \to U \setminus \{c\}$ such that every $y \in U \setminus \{c\}$ satisfies at least one of the following:
\begin{enumerate}
  \item[\textup{(i)}] $g(y) = f(y)$;
  \item[\textup{(ii)}] $g(y) = f^{-1}(y)$;
  \item[\textup{(iii)}] $y \neq \bad$, and for $z = f^{-1}(y)$, either $z = c$ or $g(z) = f^{-1}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $C = \{c, f(c), \dots, f^{L-1}(c)\}$ be the $f$-orbit of $c$ ($L \ge 3$).

\emph{Case 1: $L = 2t + 1$ is odd.} Pair $C \setminus \{c\}$ sequentially as $\{f^{1+2j}(c), f^{2+2j}(c)\}$ for $0 \le j < t$; every vertex in $C \setminus \{c\}$ satisfies (i) or (ii). The remaining set $U \setminus C$ is $f$-invariant of even cardinality $|U| - L$, so applying Lemma~\ref{lem:pair-even} to $U \setminus C$ with $\bad$ and gluing with the pairing on $C \setminus \{c\}$ resolves Case~1.

\emph{Case 2: $L = 2q \ge 4$ is even.} Since $|U|$ is odd and $L$ is even, $|U \setminus C|$ is odd, so $U \setminus C$ contains an $f$-orbit $C'$ of odd length $L' = 2t' + 1 \ge 3$. Because $|C'| \ge 3$, pick $v \in C' \setminus \{\bad\}$ and re-anchor $C' = \{v, f(v), \dots, f^{L'-1}(v)\}$. Because $L \ge 4$, the elements $f(c)$ and $f^3(c)$ of $C$ are distinct, so at least one $u = f^{k_u}(c)$ with $k_u \in \{1, 3\}$ satisfies $u \neq \bad$. Define $g$ on $(C \cup C') \setminus \{c\}$ as follows:
\begin{itemize}
  \item bridge $g(u) = v$ and $g(v) = u$;
  \item if $k_u = 1$, pair $C \setminus \{c, f(c)\} = \{f^2(c), \dots, f^{2q-1}(c)\}$ sequentially as $\{f^{2+2j}(c), f^{3+2j}(c)\}$ ($0 \le j < q - 1$);
  \item if $k_u = 3$, pair the left segment $\{f(c), f^2(c)\}$ together and pair the right segment $\{f^4(c), \dots, f^{2q-1}(c)\}$ sequentially as $\{f^{4+2j}(c), f^{5+2j}(c)\}$ ($0 \le j < q - 2$);
  \item pair $C' \setminus \{v\}$ sequentially as $\{f^{1+2j}(v), f^{2+2j}(v)\}$ ($0 \le j < t'$).
\end{itemize}
Every vertex of $((C \cup C') \setminus \{c\}) \setminus \{u, v\}$ satisfies (i) or (ii). For $y = v$: $v \neq \bad$ by choice, and its preimage $z = f^{2t'}(v)$ is paired with $f^{2t'-1}(v) = f^{-1}(z)$ (since $t' \ge 1$), giving~(iii). For $y = u$: $u \neq \bad$ by choice; if $k_u = 1$ then $z = f^{-1}(u) = c$, and if $k_u = 3$ then $z = f^{-1}(u) = f^2(c)$ is paired with $f(c) = f^{-1}(z)$, giving~(iii) in both subcases. Finally, $(U \setminus C) \setminus C'$ is $f$-invariant of even cardinality $|U| - L - L'$, so applying Lemma~\ref{lem:pair-even} on $(U \setminus C) \setminus C'$ with $\bad$ and gluing completes the proof.
\end{proof}

\section{The Odd-$N$ Theorem: $K(2k + 1) \le k$ for All $k \ge 3$}\label{sec:odd}

In this section we prove Theorem~\ref{thm:main}(a). Fix $k \ge 3$, set $N = 2k + 1$, and assume for contradiction that a complete preference profile $r$ on $[N]$ admits no $k$-stable matching.

Fix a maximum matching $M$ of the mutual top-$k$ graph $H_k$ (maximizing $|V|$ among all matchings whose edges lie in $H_k$), where $V = \{i \in [N] : M(i) \neq i\}$ and $U = [N] \setminus V$. For each $x \in [N]$, since $1 \le k + 1 \le 2k + 1 = N$, there is a unique agent $f(x) \in [N]$ with $r_x(f(x)) = k + 1$.

\subsection{Step 1: Cycle structure of $U$}

\begin{lemma}\label{lem:odd-U}
The unmatched set $U$ satisfies:
\begin{enumerate}
  \item[\textup{(1)}] $|U| \ge 3$ is odd and $H_k$ has no edges inside $U$.
  \item[\textup{(2)}] $f$ restricts to a bijection $f : U \to U$ with no $1$- or $2$-cycles.
  \item[\textup{(3)}] For every $s \in U$, $r_{f(s)}(s) = 1$, and for every $x, z \in U$ with $f(z) \neq x$, $r_x(z) \ge k + 1$.
  \item[\textup{(4)}] $|V| \ge k - 1 \ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $M$ is a fixed-point-free involution on $V$, $|V|$ is even, so $|U| = 2k + 1 - |V|$ is odd. If $|U| = 1$, say $U = \{s\}$, then every $v \in V$ is immune under $M$, so no $k$-blocking pair can exist, a contradiction. Hence $|U| \ge 3$. Any edge $\{x, y\} \in E(H_k)$ inside $U$ would augment $M$ by one edge, contradicting maximality.

\emph{Template 0 obstruction.} Fix any $s \in U$ and any fixed-point-free involution $g_U$ on $U \setminus \{s\}$, and set $\mu = M \cup g_U$ (leaving $s$ single). Every $v \in V$ is immune, so $\mu$ has a $k$-blocking pair $\{i, j\} \subseteq U$. If $i, j \in U \setminus \{s\}$, then both are matched, so $r_i(\mu(i)) \le 2k$ and $r_j(\mu(j)) \le 2k$; $k$-blocking then forces $r_i(j) \le k$ and $r_j(i) \le k$, contradicting $H_k[U] = \emptyset$. Hence one endpoint is $s$; write the pair as $\{s, y\}$ with $y \in U \setminus \{s\}$. Then $r_s(y) + k \le r_s(s) = 2k + 1$ gives $r_s(y) \le k + 1$, while $r_y(s) + k \le r_y(g_U(y)) \le 2k$ gives $r_y(s) \le k$. Since $H_k[U] = \emptyset$, we cannot have $r_s(y) \le k$, so $r_s(y) = k + 1$, i.e.\ $y = f(s)$. We conclude that
\begin{equation}\label{eq:T0}
  f(s) \in U \setminus \{s\} \qquad \text{and} \qquad r_{f(s)}(s) + k \le r_{f(s)}(g_U(f(s))).
\end{equation}

(2)--(3) Since $|U \setminus \{s\}|$ is even, there exists at least one fixed-point-free involution $g_U$ on $U \setminus \{s\}$, so \eqref{eq:T0} shows $f(s) \in U \setminus \{s\}$. Moreover, for any $z \in U \setminus \{s, f(s)\}$, the set $U \setminus \{s, f(s), z\}$ has even cardinality, so we can choose $g_U$ with $g_U(f(s)) = z$; then \eqref{eq:T0} gives
\begin{equation}\label{eq:fstep}
  r_{f(s)}(s) + k \le r_{f(s)}(z) \qquad \forall z \in U \setminus \{s, f(s)\}.
\end{equation}
If $f(f(s)) = s$, pick any $z \in U \setminus \{s, f(s)\}$ (which exists since $|U| \ge 3$); then $r_{f(s)}(s) = r_{f(s)}(f(f(s))) = k + 1$, so \eqref{eq:fstep} gives $2k + 1 \le r_{f(s)}(z) \le 2k$, a contradiction. Thus $f$ has no $2$-cycles on $U$.

Now apply \eqref{eq:fstep} with $z = f(f(s)) \in U \setminus \{s, f(s)\}$:
\[
  r_{f(s)}(s) + k \le r_{f(s)}(f(f(s))) = k + 1 \implies r_{f(s)}(s) = 1.
\]
Hence $f|_U$ is injective (if $f(x) = f(y)$, then $r_{f(x)}(x) = 1 = r_{f(x)}(y)$, so $x = y$), and therefore a bijection $U \to U$. For any $x, z \in U$ with $f(z) \neq x$, write $x = f(s)$ for the unique $s \in U$ (so $z \neq s$); if $z = x$ then $r_x(z) = 2k + 1 \ge k + 1$, and if $z \neq x$ then \eqref{eq:fstep} gives $r_x(z) \ge 1 + k = k + 1$.

(4) Pick any $x \in U$ and let $s = f^{-1}(x) \in U$. By~(3), the set $\{y \in [N] : r_x(y) \le k\}$ has cardinality $k$, contains $s$, and contains no other element of $U$. Its remaining $k - 1$ elements therefore lie in $V$, giving $|V| \ge k - 1 \ge 2$.
\end{proof}

\subsection{Step 2: Unified $U$-cleanup and $H_k[V, U] = \emptyset$}

\begin{lemma}[Unified $U$-Cleanup]\label{lem:odd-cleanup}
Let $c \in U$, $s \in V$, and let $\mu_V$ be an involution on $[N]$ supported on $V \cup \{c\}$ such that $\mu_V(s) = s$, $\mu_V(c) \in V$, and $\mu_V(w) \in (V \cup \{c\}) \setminus \{w\}$ for all $w \in V \setminus \{s\}$. Suppose further that:
\begin{itemize}
  \item for every $w \in V \setminus \{s\}$, either $r_w(\mu_V(w)) \le k$ or $w$ has no $H_k$-neighbors in $U \setminus \{c\}$;
  \item $s$ has no $H_k$-neighbors in $U \setminus \{c\}$.
\end{itemize}
Then there exist $i, j \in V \cup \{c\}$ with $i \neq j$, $\mu_V(i) \neq j$, $r_i(j) + k \le r_i(\mu_V(i))$, and $r_j(i) + k \le r_j(\mu_V(j))$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:odd-U}(2) and Lemma~\ref{lem:pair-odd} (with $\bad = f(s)$), choose a fixed-point-free involution $g_U$ on $U \setminus \{c\}$ satisfying properties (i)--(iii) of Lemma~\ref{lem:pair-odd}, and glue $\mu = \mu_V \cup g_U$ on the disjoint sets $V \cup \{c\}$ and $U \setminus \{c\}$. We claim no vertex $x \in U \setminus \{c\}$ can belong to a $k$-blocking pair $\{x, y\}$ of $\mu$.

Suppose to the contrary that $\{x, y\}$ $k$-blocks $\mu$ with $x \in U \setminus \{c\}$. Since $g_U(x) \in U \setminus \{c\}$ and $g_U(x) \neq x$, we have $r_x(\mu(x)) = r_x(g_U(x)) \le 2k$. Consider the three alternatives of Lemma~\ref{lem:pair-odd} for $x$:
\begin{itemize}
  \item \emph{Case (ii): $g_U(x) = f^{-1}(x)$.} By Lemma~\ref{lem:odd-U}(3), $r_x(\mu(x)) = 1 \le k$, so $x$ is immune, contradiction.
  \item \emph{Case (i): $g_U(x) = f(x)$.} Then $r_x(\mu(x)) = k + 1$, so $r_x(y) + k \le k + 1$ forces $r_x(y) = 1$, hence $y = f^{-1}(x) \in U$ by Lemma~\ref{lem:odd-U}(3). Since $y$ is matched in $\mu$ (either $y = c$ with $\mu(c) = \mu_V(c) \in V$, or $y \in U \setminus \{c\}$ with $\mu(y) = g_U(y) \neq y$), we have $r_y(\mu(y)) \le 2k$. Yet $r_y(x) = r_y(f(y)) = k + 1$, so $r_y(x) + k = 2k + 1 > 2k \ge r_y(\mu(y))$, contradiction.
  \item \emph{Case (iii): $x \neq f(s)$, and for $z = f^{-1}(x)$, either $z = c$ or $g_U(z) = f^{-1}(z)$.} Since $r_x(\mu(x)) \le 2k$, $k$-blocking requires $r_x(y) \le k$.
  \begin{itemize}
    \item If $y \in U$: by Lemma~\ref{lem:odd-U}(3), $r_x(y) \le k$ forces $f(y) = x$, i.e.\ $y = z$. If $y = c$, then $r_c(x) = r_c(f(c)) = k + 1$ while $r_c(\mu(c)) \le 2k$, contradiction. If $y \in U \setminus \{c\}$, then $g_U(y) = f^{-1}(y)$ gives $r_y(\mu(y)) = 1$, so $y$ is immune, contradiction.
    \item If $y = s$: then $r_s(x) + k \le r_s(s) = 2k + 1$ gives $r_s(x) \le k + 1$. Since $x \neq f(s)$, we have $r_s(x) \neq k + 1$, so $r_s(x) \le k$. Together with $r_x(s) \le k$, this yields $s \sim_H x$, contradicting the hypothesis on $s$.
    \item If $y \in V \setminus \{s\}$: by hypothesis, either $r_y(\mu_V(y)) \le k$ (making $y$ immune) or $y \not\sim_H x$. In the latter case, $y$ is matched in $\mu_V$, so $r_y(\mu_V(y)) \le 2k$, which forces $r_y(x) \le k$, giving $y \sim_H x$, contradiction.
  \end{itemize}
\end{itemize}
Thus any $k$-blocking pair $\{i, j\}$ of $\mu$ (which exists by assumption) must lie entirely in $V \cup \{c\}$.
\end{proof}

\begin{lemma}\label{lem:odd-noVU}
There are no edges of $H_k$ between $V$ and $U$: $H_k[V, U] = \emptyset$.
\end{lemma}

\begin{proof}
Suppose $a \in V$ and $c \in U$ satisfy $a \sim_H c$, and let $b = M(a) \in V$. First, $b$ has no $H_k$-neighbor $x \in U \setminus \{c\}$: otherwise replacing the edge $\{a, b\}$ in $M$ with the two disjoint edges $\{a, c\}$ and $\{b, x\}$ would produce a matching in $H_k$ covering $V \cup \{c, x\}$, contradicting maximality of $M$.

Now define $\mu_V$ on $V \cup \{c\}$ by replacing $\{a, b\}$ with $\{a, c\}$ (leaving $b$ single) and keeping $M$ on $V \setminus \{a, b\}$. Every $w \in (V \cup \{c\}) \setminus \{b\}$ satisfies $r_w(\mu_V(w)) \le k$ (since $a \sim_H c$ and $w \sim_H M(w)$) and is therefore immune. By Lemma~\ref{lem:odd-cleanup} applied with $s = b$, there is a $k$-blocking pair $\{i, j\} \subseteq V \cup \{c\}$ for $\mu_V$. Since every vertex except $b$ is immune, we must have $i = b$ and $j = b$, contradicting $i \neq j$.
\end{proof}

With Lemma~\ref{lem:odd-noVU} established, the hypotheses of Lemma~\ref{lem:odd-cleanup} on $H_k[V, U \setminus \{c\}]$ hold unconditionally for every $c \in U$, $s \in V$, and every matching $\mu_V$ on $V \cup \{c\}$ leaving only $s$ single.

\subsection{Step 3: Perfect-matching closure and $V_2$-separation}

Say a subset $W \subseteq V$ has an \emph{$H$-perfect matching} if there exists a fixed-point-free involution $g$ on $W$ such that $x \sim_H g(x)$ for all $x \in W$.

\begin{lemma}[Template 1 Obstruction]\label{lem:odd-T1}
Let $a, b \in V$ be distinct vertices such that $V \setminus \{a, b\}$ has an $H$-perfect matching. Then for every $c \in U$, at least one of the following holds:
\begin{enumerate}
  \item[\textup{(1)}] $r_b(a) \le k + 1$ and $r_a(b) + k \le r_a(c)$;
  \item[\textup{(2)}] $r_b(c) = k + 1$ and $r_c(b) + k \le r_c(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g$ be an $H$-perfect matching on $W = V \setminus \{a, b\}$, and form $\mu_V$ on $V \cup \{c\}$ by matching $\{a, c\}$, leaving $b$ single, and keeping $g$ on $W$. Every $w \in W$ is immune. By Lemmas~\ref{lem:odd-cleanup} and~\ref{lem:odd-noVU}, $\mu_V$ has a $k$-blocking pair $\{i, j\} \subseteq \{a, b, c\}$. Since $\mu_V(a) = c$, the pair is either $\{a, b\}$ or $\{b, c\}$:
\begin{itemize}
  \item If $\{i, j\} = \{a, b\}$: $r_b(a) + k \le r_b(b) = 2k + 1$ gives $r_b(a) \le k + 1$, and $r_a(b) + k \le r_a(\mu_V(a)) = r_a(c)$, yielding~(1).
  \item If $\{i, j\} = \{b, c\}$: $r_b(c) + k \le r_b(b) = 2k + 1$ gives $r_b(c) \le k + 1$, and $r_c(b) + k \le r_c(a) \le 2k$ gives $r_c(b) \le k$. By Lemma~\ref{lem:odd-noVU}, $r_b(c) \ge k + 1$, so $r_b(c) = k + 1$, yielding~(2). \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Closure and Structural Properties of $H_k{[V]}$]\label{lem:odd-closure}
For all $a, b, x, y, z, w \in V$:
\begin{enumerate}
  \item[\textup{(1)}] \emph{Closure:} If $a \neq b$ and $V \setminus \{a, b\}$ has an $H$-perfect matching, then $a \sim_H b$.
  \item[\textup{(2)}] \emph{Partner swap:} If $a \sim_H b$, then $M(a) \sim_H M(b)$, and $V \setminus \{a, b\}$ has an $H$-perfect matching.
  \item[\textup{(3)}] \emph{Transitivity across $M$:} If $M(x) \sim_H y$, $M(y) \sim_H z$, and $z \neq M(x)$, then $M(x) \sim_H z$.
  \item[\textup{(4)}] \emph{Clique step:} If $a \sim_H w$, $M(a) \sim_H w$, $M(a) \sim_H y$, and $y \neq a$, then $a \sim_H y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $|U| \ge 3$, choose $c \in U \setminus \{f(b)\}$. Then $r_b(c) \neq k + 1$, so Lemma~\ref{lem:odd-T1} forces alternative~(1): $r_a(b) + k \le r_a(c) \le 2k$, hence $r_a(b) \le k$. Reversing the roles of $a$ and $b$ gives $r_b(a) \le k$, so $a \sim_H b$.

(2) If $b = M(a)$, then $M(a) \sim_H M(b)$ is $b \sim_H a$, and $M$ restricted to $V \setminus \{a, b\}$ is an $H$-perfect matching. Otherwise $\{a, M(a)\}$ and $\{b, M(b)\}$ are disjoint $M$-edges. Matching $\{a, b\}$ and keeping $M$ on $V \setminus \{a, M(a), b, M(b)\}$ yields an $H$-perfect matching on $V \setminus \{M(a), M(b)\}$, so~(1) gives $M(a) \sim_H M(b)$. Matching $\{M(a), M(b)\}$ and keeping $M$ on the rest then gives an $H$-perfect matching on $V \setminus \{a, b\}$.

(3) The cases $z = x$, $z = y$, or $y = x$ are immediate. Otherwise the three $M$-edges $\{x, M(x)\}$, $\{y, M(y)\}$, and $\{z, M(z)\}$ are pairwise disjoint. On $V \setminus \{x, M(z)\}$, match $\{M(x), y\}$ and $\{M(y), z\}$ and keep $M$ on the rest. By~(1), $x \sim_H M(z)$; applying~(2) gives $M(x) \sim_H z$.

(4) If $y = w$ we are done; if $y = M(w)$, apply~(2) to $M(a) \sim_H w$. Otherwise $\{a, M(a)\}$, $\{w, M(w)\}$, and $\{y, M(y)\}$ are pairwise disjoint. By~(2), $a \sim_H M(w)$ and $M(a) \sim_H M(w)$. On $V \setminus \{w, M(y)\}$, match $\{a, M(w)\}$ and $\{M(a), y\}$ and keep $M$ elsewhere; by~(1), $w \sim_H M(y)$. Now on $V \setminus \{a, y\}$, match $\{M(a), M(w)\}$ and $\{w, M(y)\}$ and keep $M$ elsewhere; by~(1), $a \sim_H y$.
\end{proof}

For each $v \in V$, let $\NH(v) = \{w \in V : v \sim_H w\}$ and $\Utop(v) = \{c \in U : r_v(c) \le k\}$. Since $M(v) \in \NH(v)$, we have $|\NH(v)| \ge 1$ for all $v \in V$. Define
\[
  V_2 = \{v \in V : |\NH(v)| \ge 2\}, \qquad V_1 = V \setminus V_2 = \{v \in V : |\NH(v)| = 1\}.
\]

\begin{lemma}[$U$-Top Uniqueness and $V_2$-Invariance]\label{lem:odd-Utop}
For every $a \in V$:
\begin{enumerate}
  \item[\textup{(1)}] If $a \sim_H b$ ($b \in V$) and $c \in U$, then either $r_a(b) + k \le r_a(c)$ or both $r_b(c) = k + 1$ and $r_c(b) + k \le r_c(a)$.
  \item[\textup{(2)}] If $c \in \Utop(a)$, then $c = f(M(a))$. In particular, $|\Utop(a)| \le 1$.
  \item[\textup{(3)}] If $v \in V_2$ and $v \sim_H w$ ($w \in V$), then $w \in V_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Combine Lemma~\ref{lem:odd-closure}(2) with Lemma~\ref{lem:odd-T1}.

(2) Apply~(1) with $b = M(a)$: since $r_a(c) \le k$ and $r_a(M(a)) \ge 1$, the first alternative fails, forcing $r_{M(a)}(c) = k + 1$, i.e.\ $c = f(M(a))$.

(3) If $w \neq M(v)$, then $v$ and $M(w)$ are distinct $H_k$-neighbors of $w$. If $w = M(v)$, pick $z \in \NH(v) \setminus \{w\}$; by Lemma~\ref{lem:odd-closure}(2), $w = M(v) \sim_H M(z)$, and $M(z) \neq v$ since $z \neq w$, so $v, M(z) \in \NH(w)$ are distinct.
\end{proof}

\begin{proposition}[$V_2$-Separation]\label{prop:odd-T4}
For every $v \in V_2$ and every $c \in U$:
\begin{enumerate}
  \item[\textup{(1)}] $r_v(c) \ge k + 2$, and hence $\Utop(v) = \emptyset$;
  \item[\textup{(2)}] $r_v(w) + k \le r_v(c)$ for every $w \in \NH(v)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $|\NH(u)| \ge 2$ for every $u \in V_2$, each $u \in V_2$ has an $H_k$-neighbor with rank at least $2$. Suppose for contradiction that $v \in V_2$ and $c \in U$ satisfy $r_v(c) \le k + 1$. Pick $w \in \NH(v)$ with $r_v(w) \ge 2$. Then $r_v(w) + k \ge k + 2 > r_v(c)$, so Lemma~\ref{lem:odd-Utop}(1) forces
\[
  r_w(c) = k + 1 \qquad \text{and} \qquad r_c(w) + k \le r_c(v).
\]
By Lemma~\ref{lem:odd-Utop}(3), $w \in V_2$, so pick $z \in \NH(w)$ with $r_w(z) \ge 2$. Then $r_w(z) + k \ge k + 2 > r_w(c)$, so Lemma~\ref{lem:odd-Utop}(1) again forces $r_c(z) + k \le r_c(w)$. Summing the two inequalities gives
\[
  1 + 2k \le r_c(z) + 2k \le r_c(w) + k \le r_c(v) \le 2k,
\]
a contradiction. Thus $r_v(c) \ge k + 2$, so $\Utop(v) = \emptyset$.

(2) Let $w \in \NH(v)$. By Lemma~\ref{lem:odd-Utop}(3), $w \in V_2$, so~(1) gives $r_w(c) \ge k + 2 > k + 1$. The second alternative of Lemma~\ref{lem:odd-Utop}(1) therefore fails, forcing $r_v(w) + k \le r_v(c)$.
\end{proof}

\subsection{Step 4: The exact zero-arc identity}

Let $\cZ$ be the set of ordered pairs of distinct vertices in $V$ that mutually rank each other outside their top $k$:
\[
  \cZ = \bigl\{(x, y) \in V \times V : x \neq y,\ r_x(y) \ge k + 1,\ r_y(x) \ge k + 1\bigr\}.
\]

\begin{lemma}[Zero-Arc Identity]\label{lem:odd-zeroarc}
\[
  |\cZ| + |V|\,|U| = \sum_{v \in V} \bigl(|\NH(v)| + 2\,|\Utop(v)|\bigr).
\]
\end{lemma}

\begin{proof}
For each $v \in V$, let $\mathrm{Out}(v) = \{w \in V : w \neq v,\ r_v(w) \le k,\ r_w(v) \ge k + 1\}$. The $k$ agents in $\{w \in [N] : r_v(w) \le k\}$ partition disjointly into $\Utop(v)$, $\NH(v)$, and $\mathrm{Out}(v)$, so
\[
  |\Utop(v)| + |\NH(v)| + |\mathrm{Out}(v)| = k \qquad \forall v \in V.
\]
The $|V|(|V| - 1)$ ordered pairs $(x, y) \in V \times V$ with $x \neq y$ partition disjointly into four sets: mutual top-$k$ pairs $\{(x, y) : x \sim_H y\}$ (cardinality $\sum_{v \in V} |\NH(v)|$), forward arcs $\{(x, y) : y \in \mathrm{Out}(x)\}$ (cardinality $\sum_{v \in V} |\mathrm{Out}(v)|$), backward arcs $\{(x, y) : x \in \mathrm{Out}(y)\}$ (same cardinality $\sum_{v \in V} |\mathrm{Out}(v)|$), and $\cZ$. Therefore
\begin{align*}
  |V|^2 - |V|
  &= \sum_{v \in V} |\NH(v)| + 2 \sum_{v \in V} |\mathrm{Out}(v)| + |\cZ| \\
  &= 2k|V| - \sum_{v \in V} \bigl(|\NH(v)| + 2\,|\Utop(v)|\bigr) + |\cZ|.
\end{align*}
Since $|V| + |U| = 2k + 1$, we have $2k|V| - |V|^2 + |V| = |V|(2k + 1 - |V|) = |V|\,|U|$, and rearranging yields the stated identity.
\end{proof}

\subsection{Step 5: Four-vertex template and elimination of $V_2$}

\begin{lemma}[Template 2 Obstruction]\label{lem:odd-T2step5}
Let $a_1, b_1, a_2, b_2 \in V$ be four pairwise distinct vertices and $c \in U$ such that $r_{b_1}(a_2) \le k$ and $V \setminus \{a_1, b_1, a_2, b_2\}$ has an $H$-perfect matching. Then at least one of the following four conditions holds:
\begin{enumerate}
  \item[\textup{(1)}] $r_{a_1}(c) = k + 1$ and $r_c(a_1) + k \le r_c(b_2)$;
  \item[\textup{(2)}] $r_{a_1}(a_2) \le k + 1$ and $r_{a_2}(a_1) + k \le r_{a_2}(b_1)$;
  \item[\textup{(3)}] $r_{a_1}(b_2) \le k + 1$ and $r_{b_2}(a_1) + k \le r_{b_2}(c)$;
  \item[\textup{(4)}] $r_{a_2}(b_2) + k \le r_{a_2}(b_1)$ and $r_{b_2}(a_2) + k \le r_{b_2}(c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g$ be an $H$-perfect matching on $W = V \setminus \{a_1, b_1, a_2, b_2\}$, and form $\mu_V$ on $V \cup \{c\}$ by matching $\{b_1, a_2\}$ and $\{b_2, c\}$, leaving $a_1$ single, and keeping $g$ on $W$. Every $w \in W$ is immune, and $b_1$ is immune because $r_{b_1}(\mu_V(b_1)) = r_{b_1}(a_2) \le k$. By Lemmas~\ref{lem:odd-cleanup} and~\ref{lem:odd-noVU}, $\mu_V$ has a $k$-blocking pair $\{i, j\} \subseteq \{a_1, a_2, b_2, c\}$. Since $\mu_V(b_2) = c$, the five remaining unordered pairs are $\{a_1, c\}$, $\{a_1, a_2\}$, $\{a_1, b_2\}$, $\{a_2, b_2\}$, and $\{a_2, c\}$. The pair $\{a_2, c\}$ cannot $k$-block, because $r_{a_2}(b_1) \le 2k$ and $r_c(b_2) \le 2k$ would force $r_{a_2}(c) \le k$ and $r_c(a_2) \le k$, contradicting Lemma~\ref{lem:odd-noVU}. For $\{a_1, c\}$, $r_{a_1}(c) + k \le r_{a_1}(a_1) = 2k + 1$ and $r_c(a_1) + k \le r_c(b_2) \le 2k$ give $r_{a_1}(c) = k + 1$ by Lemma~\ref{lem:odd-noVU}, yielding~(1). The pairs $\{a_1, a_2\}$, $\{a_1, b_2\}$, and $\{a_2, b_2\}$ directly yield (2), (3), and~(4), respectively.
\end{proof}

We also record the two $H$-perfect-matching constructions on $V$ minus four vertices used to apply Lemma~\ref{lem:odd-T2step5}.

\begin{lemma}\label{lem:odd-pm4}
Let $a_2, b_1 \in V$ be distinct with $a_2 \not\sim_H b_1$.
\begin{enumerate}
  \item[\textup{(1)}] \emph{Case~2 construction:} If $u_1, u_2 \in V$ are distinct with $u_1 \not\sim_H u_2$ and $a_2, b_1$ are both $H_k$-adjacent to both $u_1, u_2$, then $V \setminus \{u_1, u_2, a_2, b_1\}$ has an $H$-perfect matching.
  \item[\textup{(2)}] \emph{Case~1 construction:} If $b_2 \in V \setminus \{b_1\}$ satisfies $a_2 \sim_H b_2$ and $M(a_2) \not\sim_H b_1$, then $V \setminus \{M(b_1), b_1, a_2, b_2\}$ has an $H$-perfect matching.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Set $W_4 = V \setminus \{u_1, u_2, a_2, b_1\}$, $X = \{a_2, b_1\}$, $Y = \{u_1, u_2\}$, $L_A = \{M(u_1), M(u_2)\} \setminus X$, and $L_B = \{M(a_2), M(b_1)\} \setminus Y$. By Lemma~\ref{lem:odd-closure}(2), every $p \in L_A$ and every $q \in L_B$ satisfy $p \sim_H q$; in particular $L_A \cap L_B = \emptyset$. Also $L_A \cup L_B \subseteq W_4$: for example, $M(u_1) \notin Y$ since $M(u_1) \neq u_1$ and $u_1 \not\sim_H u_2$, and similarly for $M(u_2), M(a_2), M(b_1)$. Since $M$ is an involution mapping $\{M(u_1), M(u_2)\} \cap X$ bijectively onto $\{M(a_2), M(b_1)\} \cap Y$, we have $|L_A| = 2 - |\{M(u_1), M(u_2)\} \cap X| = 2 - |\{M(a_2), M(b_1)\} \cap Y| = |L_B|$. Pick any bijection $e : L_A \to L_B$ and pair $p$ with $e(p)$; every remaining vertex $z \in W_4 \setminus (L_A \cup L_B)$ satisfies $M(z) \in W_4 \setminus (L_A \cup L_B)$ and is matched to $M(z)$.

(2) Let $a_1 = M(b_1)$ and $W = V \setminus \{a_1, b_1, a_2, b_2\}$. Because $a_2 \not\sim_H b_1$ and $M(a_2) \not\sim_H b_1$, the vertices $M(a_2)$ and $M(b_2)$ are distinct from $b_1$ and $a_1$ (by Lemma~\ref{lem:odd-closure}(2), $b_1 = M(b_2)$ would give $M(a_2) \sim_H b_1$). If $b_2 = M(a_2)$, then $M$ leaves $W$ invariant and restricts to an $H$-perfect matching on $W$. Otherwise $M(a_2), M(b_2) \in W$ are distinct and $M(a_2) \sim_H M(b_2)$ by Lemma~\ref{lem:odd-closure}(2); pairing $\{M(a_2), M(b_2)\}$ and keeping $M$ on $W \setminus \{M(a_2), M(b_2)\}$ gives an $H$-perfect matching on $W$.
\end{proof}

\begin{proposition}\label{prop:odd-V2empty}
$V_2 = \emptyset$.
\end{proposition}

\begin{proof}
Assume for contradiction that $V_2 \neq \emptyset$. For each $v \in V_2$, let $w_1(v), w_2(v) \in \NH(v)$ be the unique neighbors achieving the largest and second-largest ranks $r_v(w)$ among $w \in \NH(v)$, so $r_v(w_2(v)) < r_v(w_1(v)) \le k$. Because $\NH(v) \setminus \{w_1(v)\}$ has size $|\NH(v)| - 1$ and every element $w$ of it satisfies $r_v(w) \le r_v(w_2(v))$, we have
\begin{equation}\label{eq:r2ge}
  |\NH(v)| - 1 \le r_v(w_2(v)) \qquad \forall v \in V_2.
\end{equation}
Define the interval set
\[
  I_2(v) = \bigl\{x \in [N] : k + 1 \le r_v(x) < r_v(w_2(v)) + k\bigr\}.
\]
Since $1 \le r_v(w_2(v)) < k$, we have $k + 1 \le r_v(w_2(v)) + k \le 2k < N$, so $|I_2(v)| = r_v(w_2(v)) - 1$. Moreover, every $x \in I_2(v)$ satisfies $x \neq v$ (as $r_v(v) = 2k + 1$), $x \notin U$ (by Proposition~\ref{prop:odd-T4}(2), every $c \in U$ has $r_v(c) \ge r_v(w_1(v)) + k > r_v(w_2(v)) + k$), and $v \not\sim_H x$ (as $r_v(x) \ge k + 1$). Hence $I_2(v) \subseteq V \setminus \NH(v)$.

Partition the pairs $\{(a_2, b_1) : a_2 \in V_2,\ b_1 \in I_2(a_2)\}$ into
\begin{align*}
  \cG   &= \bigl\{(a_2, b_1) \in V_2 \times V : b_1 \in I_2(a_2),\ r_{b_1}(a_2) \le k\bigr\}, \\
  \cP_0 &= \bigl\{(a_2, b_1) \in V_2 \times V : b_1 \in I_2(a_2),\ r_{b_1}(a_2) \ge k + 1\bigr\}.
\end{align*}
Then $|\cG| + |\cP_0| = \sum_{v \in V_2} (r_v(w_2(v)) - 1)$ and $\cP_0 \subseteq \cZ$, so $|\cP_0| \le |\cZ|$.

\medskip
\noindent\textbf{Claim.} \emph{For every $(a_2, b_1) \in \cG$, we have $M(a_2) \not\sim_H b_1$, $r_{M(b_1)}(a_2) = k + 1$, and $r_{a_2}(M(b_1)) < r_{a_2}(w_2(a_2))$.}

\emph{Proof of Claim.} Write $u_1 = w_1(a_2)$ and $u_2 = w_2(a_2)$. By Lemma~\ref{lem:odd-Utop}(3), $u_1, u_2 \in V_2$. Since $a_2 \not\sim_H b_1$, we have $b_1 \notin \{u_1, u_2\}$.

First suppose for contradiction that $M(a_2) \sim_H b_1$. We claim $u_1 \not\sim_H u_2$: if $u_1 \sim_H u_2$, then either $u_2 = M(a_2)$ (in which case Lemma~\ref{lem:odd-closure}(4) applied to $a_2 \sim_H u_1$, $M(a_2) \sim_H u_1$, $M(a_2) \sim_H b_1$ gives $a_2 \sim_H b_1$, contradiction) or $u_2 \neq M(a_2)$ (in which case $M(M(a_2)) \sim_H u_1$ and $M(u_1) \sim_H M(u_2)$ via Lemma~\ref{lem:odd-closure}(2)--(3) yield $a_2 \sim_H M(u_2)$, and then Lemma~\ref{lem:odd-closure}(4) with $w = M(u_2)$ again gives $a_2 \sim_H b_1$, contradiction). Next, since $M(M(b_1)) \sim_H M(a_2)$ and $M(M(a_2)) \sim_H u_i$ for $i \in \{1, 2\}$, Lemma~\ref{lem:odd-closure}(3) yields $b_1 \sim_H u_1$ and $b_1 \sim_H u_2$. Thus Lemma~\ref{lem:odd-pm4}(1) produces an $H$-perfect matching on $V \setminus \{u_1, u_2, a_2, b_1\}$. Pick any $c_0 \in U$. Applying Lemma~\ref{lem:odd-T2step5} with $(a_1, b_1, a_2, b_2, c) = (u_2, b_1, a_2, u_1, c_0)$:
\begin{itemize}
  \item (1) fails since $u_2 \in V_2 \implies r_{u_2}(c_0) \ge k + 2$ (Proposition~\ref{prop:odd-T4}(1));
  \item (2) fails since $r_{a_2}(b_1) < r_{a_2}(u_2) + k$;
  \item (4) fails since $r_{a_2}(b_1) < r_{a_2}(u_2) + k < r_{a_2}(u_1) + k$.
\end{itemize}
Hence~(3) holds: $r_{u_1}(u_2) + k \le r_{u_1}(c_0) \le 2k$, giving $r_{u_1}(u_2) \le k$. Swapping the roles of $u_1$ and $u_2$ in Lemma~\ref{lem:odd-T2step5} yields $r_{u_2}(u_1) \le k$, so $u_1 \sim_H u_2$, a contradiction. Therefore $M(a_2) \not\sim_H b_1$.

Now set $a_1 = M(b_1) \in V$. Since $a_2 \not\sim_H b_1$ and $M(a_2) \not\sim_H b_1$, we have $a_1 \neq a_2$ and $a_1 \not\sim_H a_2$ (by Lemma~\ref{lem:odd-closure}(2)). Moreover, for any $u \in \NH(a_2)$, we have $a_1 \not\sim_H u$: otherwise $M(a_2) \sim_H M(u)$ and $M(M(u)) \sim_H a_1$ would give $M(a_2) \sim_H a_1$ by Lemma~\ref{lem:odd-closure}(3) (as $a_1 \neq M(a_2)$), and Lemma~\ref{lem:odd-closure}(2) would yield $a_2 \sim_H b_1$, contradiction. In particular, $a_1 \notin \{u_1, u_2\}$ and $a_1 \not\sim_H u_1, u_2$.

Choose $b_2 \in \{u_1, u_2\}$ with $b_2 \neq f(a_1)$ (possible since $u_1 \neq u_2$) and $c \in U \setminus \{f(a_1)\}$ (possible since $|U| \ge 3$). Note that $r_{a_2}(b_1) < r_{a_2}(u_2) + k \le r_{a_2}(b_2) + k$. By Lemma~\ref{lem:odd-pm4}(2), $V \setminus \{a_1, b_1, a_2, b_2\}$ has an $H$-perfect matching, so Lemma~\ref{lem:odd-T2step5} applies:
\begin{itemize}
  \item (1) fails since $c \neq f(a_1)$;
  \item (3) fails: $r_{b_2}(a_1) + k \le r_{b_2}(c) \le 2k$ would give $r_{b_2}(a_1) \le k$, and $a_1 \not\sim_H b_2$ would force $r_{a_1}(b_2) = k + 1$, contradicting $b_2 \neq f(a_1)$;
  \item (4) fails since $r_{a_2}(b_1) < r_{a_2}(b_2) + k$.
\end{itemize}
Therefore~(2) must hold: $r_{a_1}(a_2) \le k + 1$ and $r_{a_2}(a_1) + k \le r_{a_2}(b_1)$. Since $r_{a_2}(b_1) \le 2k$, we get $r_{a_2}(a_1) \le k$; combined with $a_1 \not\sim_H a_2$, this forces $r_{a_1}(a_2) = k + 1$. Finally, $r_{a_2}(a_1) + k \le r_{a_2}(b_1) < r_{a_2}(u_2) + k$ yields $r_{a_2}(a_1) < r_{a_2}(w_2(a_2))$, proving the Claim.

\medskip
By the Claim, the projection $(a_2, b_1) \mapsto b_1$ is injective on $\cG$ (since $a_2 = f(M(b_1))$ is uniquely determined by $b_1$). Setting
\[
  B_1 = \{b_1 \in V_1 : \exists a_2,\ (a_2, b_1) \in \cG\}, \qquad
  B_2 = \{b_1 \in V_2 : \exists a_2,\ (a_2, b_1) \in \cG\},
\]
we have $|\cG| = |B_1| + |B_2|$ and $|B_2| \le |V_2|$. Moreover, for every $b_1 \in B_1$, its witness $a_2 \in V_2 \subseteq V$ satisfies $f(M(b_1)) = a_2 \notin U$, so Lemma~\ref{lem:odd-Utop}(2) forces $|\Utop(b_1)| = 0$.

Now apply Lemma~\ref{lem:odd-zeroarc} using the partition $V = (V_1 \setminus B_1) \sqcup B_1 \sqcup V_2$. Every $v \in V_1 \setminus B_1$ has $|\NH(v)| + 2|\Utop(v)| \le 1 + 2 = 3$; every $v \in B_1$ has $|\NH(v)| + 2|\Utop(v)| = 1 + 0 = 1$; and every $v \in V_2$ has $|\Utop(v)| = 0$ (Proposition~\ref{prop:odd-T4}(1)). Since $|U| \ge 3$ and $|\cP_0| \le |\cZ|$,
\begin{align*}
  |\cP_0| + 3|V_1 \setminus B_1| + 3|B_1| + 3|V_2|
  &\le |\cZ| + |V|\,|U| \\
  &= \sum_{v \in V} \bigl(|\NH(v)| + 2|\Utop(v)|\bigr) \\
  &\le 3|V_1 \setminus B_1| + |B_1| + \sum_{v \in V_2} |\NH(v)|.
\end{align*}
Canceling $3|V_1 \setminus B_1|$ and adding $|\cG| = |B_1| + |B_2|$ to the identity $|\cG| + |\cP_0| + 2|V_2| = \sum_{v \in V_2} (r_v(w_2(v)) + 1)$ yields
\[
  \sum_{v \in V_2} \bigl(r_v(w_2(v)) + 1\bigr) + |B_1| + \bigl(|V_2| - |B_2|\bigr) \le \sum_{v \in V_2} |\NH(v)|.
\]
On the other hand, \eqref{eq:r2ge} gives $|\NH(v)| \le r_v(w_2(v)) + 1$ for every $v \in V_2$. Therefore equality holds everywhere: $|B_1| = 0$, $|B_2| = |V_2| > 0$, and $r_v(w_2(v)) + 1 = |\NH(v)|$ for every $v \in V_2$.

In particular, $|\cG| = |B_2| > 0$; pick any $(a_2, b_1) \in \cG$. By the Claim, $M(b_1) \notin \NH(a_2)$ (otherwise Lemma~\ref{lem:odd-closure}(2) gives $M(a_2) \sim_H b_1$, contradicting the Claim) and $r_{a_2}(M(b_1)) < r_{a_2}(w_2(a_2))$. Hence $\{M(b_1)\} \cup (\NH(a_2) \setminus \{w_1(a_2)\})$ is a subset of $\{w \in [N] : r_{a_2}(w) \le r_{a_2}(w_2(a_2))\}$ of size $1 + (|\NH(a_2)| - 1) = |\NH(a_2)|$, whereas the latter set has size $r_{a_2}(w_2(a_2)) = |\NH(a_2)| - 1$, a contradiction.
\end{proof}

\subsection{Step 6: Final contradiction on $V_2 = \emptyset$}

\begin{theorem}\label{thm:odd}
For every integer $k \ge 3$, $K(2k + 1) \le k$.
\end{theorem}

\begin{proof}
Continue under the assumption that no $k$-stable matching exists on $[2k+1]$. By Proposition~\ref{prop:odd-V2empty}, $|\NH(v)| = 1$ (so $\NH(v) = \{M(v)\}$) for every $v \in V$. Since $|\Utop(v)| \le 1$ by Lemma~\ref{lem:odd-Utop}(2), every $v \in V$ satisfies $|\NH(v)| + 2|\Utop(v)| \le 3$. By Lemma~\ref{lem:odd-zeroarc}, $|U| \ge 3$, and $|V| \ge k - 1 \ge 2 > 0$,
\[
  |\cZ| + 3|V| \le |\cZ| + |V|\,|U| = \sum_{v \in V} \bigl(1 + 2|\Utop(v)|\bigr) \le 3|V|.
\]
Therefore equality holds throughout: $\cZ = \emptyset$, $|U| = 3$, and $|\Utop(v)| = 1$ for every $v \in V$. Since $|V| = (2k + 1) - 3 = 2k - 2$ and $k \ge 3$, we have $|V| \ge 4$. Moreover, by Lemma~\ref{lem:odd-Utop}(2), for every $v \in V$ we have $f(M(v)) \in U$, $r_v(f(M(v))) \le k$, and hence $f(M(v)) \neq f(v)$ (since $r_v(f(v)) = k + 1$).

\emph{Arc-forcing property.} Suppose $b_1, a_2 \in V$ satisfy $a_2 \notin \{b_1, M(b_1)\}$ and $r_{b_1}(a_2) \le k$. Set $a_1 = M(b_1)$, $b_2 = M(a_2)$, and $c = f(a_2) \in U$. Since $a_2 = M(b_2)$, we have $r_{b_2}(c) \le k$, and $M$ restricted to $V \setminus \{a_1, b_1, a_2, b_2\}$ is an $H$-perfect matching. Apply Lemma~\ref{lem:odd-T2step5}:
\begin{itemize}
  \item (3) and~(4) both fail because $r_{b_2}(c) \le k$ implies $r_{b_2}(\cdot) + k \ge 1 + k > r_{b_2}(c)$;
  \item (2) fails: $r_{a_2}(a_1) + k \le r_{a_2}(b_1) \le 2k$ would give $r_{a_2}(a_1) \le k$, while $a_2 \in V$ and $f(a_1) \in U$ imply $r_{a_1}(a_2) \neq k + 1$, forcing $r_{a_1}(a_2) \le k$ and hence $a_1 \sim_H a_2$, contradicting $\NH(a_1) = \{b_1\}$.
\end{itemize}
Consequently~(1) holds: $r_{a_1}(c) = k + 1$, so
\begin{equation}\label{eq:arcforce}
  b_1, a_2 \in V,\ a_2 \notin \{b_1, M(b_1)\},\ r_{b_1}(a_2) \le k \implies f(M(b_1)) = f(a_2).
\end{equation}

Finally, since $|V| \ge 4$, choose two disjoint $M$-edges $\{p, q\}$ ($q = M(p)$) and $\{x, y\}$ ($y = M(x)$). Because $\cZ = \emptyset$, the pairs $\{p, x\}$ and $\{p, y\}$ are each oriented (at least one direction has rank $\le k$). Applying \eqref{eq:arcforce} to $\{p, x\}$ yields $f(q) = f(x)$ or $f(y) = f(p)$, and applying \eqref{eq:arcforce} to $\{p, y\}$ yields $f(q) = f(y)$ or $f(x) = f(p)$. All four combinations immediately contradict $f(p) \neq f(q)$ or $f(x) \neq f(y)$:
\begin{itemize}
  \item $f(q) = f(x)$ and $f(q) = f(y) \implies f(x) = f(y)$;
  \item $f(q) = f(x)$ and $f(x) = f(p) \implies f(q) = f(p)$;
  \item $f(y) = f(p)$ and $f(q) = f(y) \implies f(q) = f(p)$;
  \item $f(y) = f(p)$ and $f(x) = f(p) \implies f(x) = f(y)$.
\end{itemize}
This contradiction completes the proof of Theorem~\ref{thm:odd}.
\end{proof}

\begin{corollary}\label{cor:refute}
There is no $N_0 \ge 3$ such that $K(N) = \lceil N/2 \rceil$ for all $N \ge N_0$.
\end{corollary}

\begin{proof}
Given any $N_0 \ge 3$, $N = 2N_0 + 1 \ge N_0$ satisfies $K(2N_0 + 1) \le N_0 < N_0 + 1 = \lceil (2N_0 + 1)/2 \rceil$ by Theorem~\ref{thm:odd}.
\end{proof}

\section{The Even-$N$ Theorem: $K(2k + 2) \le k$ for All $k \ge 3$}\label{sec:even}

We now prove Theorem~\ref{thm:main}(b), extending our strict improvement below $\lceil N/2 \rceil$ to all even $N \ge 8$ (where $\lfloor N/2 \rfloor = \lceil N/2 \rceil = k + 1$, so $K(2k + 2) \le k$ beats both $\lceil N/2 \rceil$ and $\lfloor N/2 \rfloor$).

Fix $k \ge 3$, set $N = 2k + 2$, and assume for contradiction that a complete preference profile $r$ on $[N]$ admits no $k$-stable matching. As before, let $M$ be a maximum matching of $H_k$, $V = \{i \in [N] : M(i) \neq i\}$, and $U = [N] \setminus V$. For every $x \in [N]$, let $f(x)$ be the unique agent with $r_x(f(x)) = k + 1$, and let $\ell(x)$ be the unique agent with $r_x(\ell(x)) = 2k + 1 = N - 1$ (the worst non-self partner of $x$).

\subsection{Step 1: Last-partner pseudoforest and star structure of $U$}

\begin{lemma}[Star Structure of $U$]\label{lem:even-star}
There exists a unique agent $u^* \in U$ such that, setting $U' = U \setminus \{u^*\}$:
\begin{enumerate}
  \item[\textup{(1)}] $|U'| \ge 3$ is odd, $H_k[U] = \emptyset$, and $\ell(u) = u^*$ (i.e.\ $r_u(u^*) = 2k + 1$) for every $u \in U'$.
  \item[\textup{(2)}] $f$ restricts to a bijection $f : U' \to U'$ with no $1$- or $2$-cycles.
  \item[\textup{(3)}] For every $s \in U'$, $r_{f(s)}(s) = 1$, and for every $x, z \in U'$ with $f(z) \neq x$, $r_x(z) \ge k + 1$.
  \item[\textup{(4)}] $|V| \ge k - 1 \ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $|V|$ is even and $N = 2k + 2$ is even, $|U|$ is even. If $|U| = 0$ then $M$ is $k$-stable; if $|U| = 2$ then pairing the two vertices of $U$ with $M$ on $V$ is $k$-stable (since $V$ is immune and the two vertices of $U$ are matched to each other). Hence $|U| = 2t \ge 4$. By maximality of $M$, $H_k[U] = \emptyset$.

\emph{Perfect-matching obstruction on $U$.} Let $g_U$ be any fixed-point-free involution on $U$, and consider $\mu = M \cup g_U$. Every $v \in V$ is immune, so $\mu$ has a $k$-blocking pair $\{x, y\} \subseteq U$. Since both $x$ and $y$ are matched, $r_x(g_U(x)) \le 2k + 1$ and $r_y(g_U(y)) \le 2k + 1$, forcing $r_x(y) \le k + 1$ and $r_y(x) \le k + 1$. Since $H_k[U] = \emptyset$, at least one endpoint (say $x$) has $r_x(y) = k + 1$ (so $y = f(x)$); then $r_x(y) + k \le r_x(g_U(x)) \le 2k + 1$ forces $r_x(g_U(x)) = 2k + 1$, i.e.\ $g_U(x) = \ell(x)$, together with $r_y(x) + k \le r_y(g_U(y))$.

Now form the undirected \emph{bad graph} $B$ on $U$ with edge set
\[
  E(B) = \bigl\{\{u, w\} \subseteq U : u \neq w,\ \text{and } w = \ell(u) \text{ or } u = \ell(w)\bigr\}.
\]
Because every perfect matching $g_U$ of $U$ must contain at least one edge $\{x, \ell(x)\} \in E(B)$, the complement graph $G = K_U \setminus B$ has no perfect matching. By Tutte's $1$-factor theorem \cite{Tutte1947}, there exists a subset $S \subseteq U$ such that $G - S$ has $q > |S|$ odd connected components; since $|U|$ is even, $q \equiv |S| \pmod{2}$, so $q \ge |S| + 2 \ge 2$. Let $C_1, \dots, C_p$ be all connected components of $G - S$ (including any even components), with sizes $m_i = |C_i| \ge 1$, so $p \ge q \ge |S| + 2$ and $n' := |U \setminus S| = \sum_{i=1}^p m_i$.

Every pair of vertices in distinct components of $G - S$ is a non-edge of $G$, hence an edge of $B[U \setminus S]$. On the other hand, each vertex $u \in U \setminus S$ contributes at most one edge $\{u, \ell(u)\}$ to $E(B[U \setminus S])$, so $|E(B[U \setminus S])| \le n'$. Thus
\[
  \sum_{1 \le i < j \le p} m_i m_j \le n'.
\]
For fixed $p \ge 2$ and $n' = \sum_{i=1}^p m_i$ with $m_i \ge 1$, convexity of $\sum m_i^2$ implies $\sum_{i=1}^p m_i^2 \le (p - 1) + (n' - p + 1)^2$, whence
\[
  2 \sum_{1 \le i < j \le p} m_i m_j = (n')^2 - \sum_{i=1}^p m_i^2 \ge (p - 1)(2n' - p).
\]
Consequently $(p - 1)(2n' - p) \le 2n'$, i.e.\ $(2p - 4)n' \le p(p - 1)$. We analyze the possible values of $p$:
\begin{itemize}
  \item \emph{$p \ge 4$:} Since $n' \ge p$, we obtain $(2p - 4)p \le (2p - 4)n' \le p(p - 1)$, so $p(p - 3) \le 0$, contradicting $p \ge 4$.
  \item \emph{$p = 3$:} From $(2p - 4)n' \le p(p - 1)$ we obtain $2n' \le 6$, so $n' = 3$ and $m_1 = m_2 = m_3 = 1$. Thus all three components of $G - S$ are odd, giving $q = 3$. Then $3 = q \ge |S| + 2$ and $q \equiv |S| \pmod{2}$ force $|S| = 1$ and $|U| = |S| + n' = 4$. Write $U \setminus S = \{x, y, z\}$ and $S = \{w\}$. All three pairs in $\{x, y, z\}$ lie in $E(B)$. Since each vertex has at most one $\ell$-arrow, the three arrows among $\{x, y, z\}$ must form a directed $3$-cycle; relabeling, $\ell(x) = y$, $\ell(y) = z$, and $\ell(z) = x$. At least two of $\{x, y, z\}$ differ from $\ell(w)$; rotating the $3$-cycle, we may assume $\ell(w) \neq y$ and $\ell(w) \neq z$.
  \begin{itemize}
    \item In $g_1 = \{\{w, z\}, \{x, y\}\}$, only $x$ is matched to its $\ell$-partner ($y$). The obstruction therefore forces $f(x) \in \{w, z\}$ and $r_{f(x)}(x) + k \le r_{f(x)}(g_1(f(x)))$. Since $r_z(x) = 2k + 1$ makes $r_z(x) + k \le r_z(w)$ impossible, we get $f(x) = w$ and $r_w(x) + k \le r_w(z)$.
    \item In $g_2 = \{\{w, y\}, \{z, x\}\}$, only $z$ is matched to its $\ell$-partner ($x$). Since $r_y(z) = 2k + 1$, the obstruction forces $f(z) = w$ and $r_w(z) + k \le r_w(y)$.
  \end{itemize}
  Summing yields $1 + 2k \le r_w(x) + 2k \le r_w(y) \le 2k$ (since $y \neq \ell(w)$), a contradiction.
  \item \emph{$p = 2$:} Since $2 = p \ge q \ge |S| + 2$, we have $|S| = 0$, $q = 2$, and $m_1, m_2$ odd with $m_1 + m_2 = 2t$ and $m_1 m_2 \le m_1 + m_2$. Thus $(m_1 - 1)(m_2 - 1) \le 1$; as $m_1 - 1$ and $m_2 - 1$ are even, one of them is $0$. Relabeling, $m_1 = 1$ and $m_2 = 2t - 1$. Let $C_1 = \{u^*\}$ and $U' = C_2 = U \setminus \{u^*\}$. Then $\{u^*, u\} \in E(B)$ for every $u \in U'$.
\end{itemize}

Suppose for contradiction that some $b \in U'$ satisfies $\ell(b) \neq u^*$. Since $\{u^*, b\} \in E(B)$, we must have $\ell(u^*) = b$, and consequently $\ell(u) = u^*$ for every $u \in U' \setminus \{b\}$. Choose any perfect matching $g_U$ of $U$ containing the edge $\{u^*, b\}$ together with any perfect matching of $U' \setminus \{b\}$. Under $g_U$, neither $b$ (matched to $u^* \neq \ell(b)$) nor any $u \in U' \setminus \{b\}$ (matched inside $U' \setminus \{b\}$, hence not to $u^* = \ell(u)$) is matched to its $\ell$-partner; only $u^*$ is matched to $\ell(u^*) = b$. The obstruction therefore forces $y = f(u^*) \in U' \setminus \{b\}$ with $r_y(u^*) + k \le r_y(g_U(y)) \le 2k + 1$, contradicting $r_y(u^*) = 2k + 1$ (since $\ell(y) = u^*$).

Therefore $\ell(u) = u^*$ for every $u \in U'$. Uniqueness of $u^*$ is immediate since $|U'| \ge 3$ and each $u \in U'$ has a unique $\ell(u)$. This establishes~(1).

For (2)--(4): fix any $s \in U'$ and any fixed-point-free involution $g'$ on $U' \setminus \{s\}$, and apply the perfect-matching obstruction to $g_U = \{\{u^*, s\}\} \cup g'$. No $w \in U' \setminus \{s\}$ is matched to $u^* = \ell(w)$. Moreover, $u^*$ cannot be the $\ell$-endpoint of a blocking pair $\{u^*, y\}$ with $y \in U' \setminus \{s\}$, because every such $y$ has $r_y(u^*) = 2k + 1$ and cannot gain $k$ positions. Hence $s$ must be the $\ell$-endpoint, forcing
\[
  f(s) \in U' \setminus \{s\} \qquad \text{and} \qquad r_{f(s)}(s) + k \le r_{f(s)}(g'(f(s))).
\]
Notice also that for every $w \in U' \setminus \{s, f(s)\}$, we have $w \neq u^* = \ell(f(s))$, so $r_{f(s)}(w) \le 2k$; moreover, for every $x \in U'$, $u^* \notin \{y \in [N] : r_x(y) \le k\}$ because $r_x(u^*) = 2k + 1 > k$ by~(1). Repeating the exact proof of Lemma~\ref{lem:odd-U}(2)--(4) on $U'$ yields (2), (3), and~(4).
\end{proof}

\subsection{Step 2: $H_k[V, U] = \emptyset$ and exclusion of $u^*$ from top-$k$ lists}

\begin{lemma}\label{lem:even-noVu}
Every $v \in V$ satisfies:
\begin{enumerate}
  \item[\textup{(1)}] $H_k[V, U'] = \emptyset$;
  \item[\textup{(2)}] $H_k[V, \{u^*\}] = \emptyset$ (so $H_k[V, U] = \emptyset$);
  \item[\textup{(3)}] $r_v(u^*) \ge k + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first note a general \emph{even-$N$ $U'$-cleanup} property: let $c \in U'$, $s \in V$, and let $\mu_V$ be a fixed-point-free involution on $V \cup \{c, u^*\}$ with $\mu_V(s) = u^*$ and $\mu_V(c) \in V$. Pair $U' \setminus \{c\}$ by Lemma~\ref{lem:pair-odd} with $\bad = f(s)$, and set $\mu = \mu_V \cup g_U$. Then every $x \in U' \setminus \{c\}$ satisfies $g_U(x) \in U' \setminus \{c\}$, hence $g_U(x) \neq u^* = \ell(x)$, so $r_x(g_U(x)) \le 2k$. Checking every candidate partner $y$ for $x \in U' \setminus \{c\}$:
\begin{itemize}
  \item $y \in U' \setminus \{c\}$ is impossible exactly as in Lemma~\ref{lem:odd-cleanup} (since $r_z(g_U(z)) \le 2k$ for all $z \in U' \setminus \{c\}$);
  \item $y = c$ is impossible: $r_x(c) \le k \implies x = f(c) \implies r_c(x) = k + 1$, whereas $\mu_V(c) \in V$ implies $\mu_V(c) \neq u^* = \ell(c)$, so $r_c(\mu_V(c)) \le 2k$ and $r_c(x) + k > 2k$;
  \item $y = u^*$ is impossible because $r_x(u^*) = 2k + 1 > k$;
  \item $y = s$: $r_s(x) + k \le r_s(u^*) \le 2k + 1$ gives $r_s(x) \le k + 1$. Since $x \neq f(s)$ on bridges (and $g_U(x) = f^{-1}(x)$ is immune, while $g_U(x) = f(x)$ requires $r_x(s) = 1$, impossible since $r_x(f^{-1}(x)) = 1$ and $s \in V$), we get $r_s(x) \le k$, hence $s \sim_H x$;
  \item $y \in V \setminus \{s\}$: impossible if $y$ is immune, or if $r_y(\mu_V(y)) \le 2k$ and $y \not\sim_H x$, or if $r_y(x) \ge k + 2$.
\end{itemize}

(1) Suppose $a \in V$ and $c \in U'$ satisfy $a \sim_H c$, and let $b = M(a) \in V$. By maximality of $M$, $b$ has no $H_k$-neighbor in $U' \setminus \{c\}$. Form $\mu_V$ on $V \cup \{c, u^*\}$ by matching $\{a, c\}$ and $\{b, u^*\}$ and keeping $M$ on $V \setminus \{a, b\}$. Every $w \in (V \cup \{c\}) \setminus \{b\}$ is immune, so the cleanup above isolates any $k$-blocking pair of $\mu$ inside $\{b, u^*\}$, which is already matched in $\mu_V$---a contradiction.

(2) Suppose $v \in V$ satisfies $v \sim_H u^*$, and let $b = M(v) \in V$. Since $|U'| \ge 3$, pick $s \in U' \setminus \{\ell(b)\}$, so $r_b(s) \le 2k$. Pair $U' \setminus \{s\}$ via Lemma~\ref{lem:pair-odd} (with any $\bad$) to get $g_U$, and define $\mu$ by matching $\{v, u^*\}$, $\{b, s\}$, $M$ on $V \setminus \{v, b\}$, and $g_U$ on $U' \setminus \{s\}$. Then $V \setminus \{v, b\}$, $v$, and $u^*$ are all immune. For $x \in U' \setminus \{s\}$, we have $r_x(g_U(x)) \le 2k$, so $x$ cannot $k$-block with $U' \setminus \{s\}$ (Lemma~\ref{lem:pair-odd}), nor with $s$ (since $r_x(s) \le k \implies x = f(s) \implies r_s(x) = k + 1$, whereas $b \neq u^* = \ell(s)$ gives $r_s(b) \le 2k$), nor with $b$ (since $r_b(s) \le 2k$ would force $r_b(x) \le k$ and $r_x(b) \le k$, contradicting~(1)). Only the already-matched pair $\{b, s\}$ remains, a contradiction.

(3) Suppose for contradiction that some $v \in V$ satisfies $r_v(u^*) \le k$, and let $b = M(v) \in V$. Choose $s \in U' \setminus \{\ell(b)\}$ (so $r_b(s) \le 2k$), pair $U' \setminus \{s\}$ via Lemma~\ref{lem:pair-odd}, and form $\mu$ by matching $\{v, u^*\}$, $\{b, s\}$, $M$ on $V \setminus \{v, b\}$, and $g_U$ on $U' \setminus \{s\}$. Now $V \setminus \{v, b\}$ and $v$ (since $r_v(u^*) \le k$) are immune. Exactly as in~(2), no $x \in U' \setminus \{s\}$ can $k$-block with $U' \setminus \{s\}$, $s$, $b$, or $u^*$ (since $r_x(u^*) = 2k + 1$). Also $\{s, u^*\}$ cannot block (since $r_s(u^*) = 2k + 1$), and $\{b, s\}$ is matched. Therefore the sole remaining pair $\{u^*, b\}$ must $k$-block $\mu$:
\[
  r_b(u^*) + k \le r_b(s) \le 2k \qquad \text{and} \qquad r_{u^*}(b) + k \le r_{u^*}(v) \le 2k + 1.
\]
The first inequality gives $r_b(u^*) \le k$. By~(2), $b \not\sim_H u^*$, so $r_{u^*}(b) \ge k + 1$; the second inequality then forces $r_{u^*}(b) = k + 1$ and $r_{u^*}(v) = 2k + 1$, i.e.\ $v = \ell(u^*)$.

Now repeat the exact same argument with the roles of $v$ and $b = M(v)$ swapped (valid because we have just established $r_b(u^*) \le k$). This forces $b = \ell(u^*) = v$, contradicting $M(v) \neq v$.
\end{proof}

\subsection{Step 3: Closure, $V_2$-separation including $u^*$, and final contradiction}

\begin{lemma}[Even-$N$ Template 1, Closure, and $V_2$-Separation]\label{lem:even-T1T4}
Let $V_2 = \{v \in V : |\NH(v)| \ge 2\}$ and $\Utop(v) = \{c \in U : r_v(c) \le k\}$.
\begin{enumerate}
  \item[\textup{(1)}] \emph{Template 1:} If $v_1, v_2 \in V$ are distinct, $V \setminus \{v_1, v_2\}$ has an $H$-perfect matching, and $c \in U' \setminus \{\ell(v_1)\}$, then either $r_{v_2}(v_1) \le k + 1$ and $r_{v_1}(v_2) + k \le r_{v_1}(c)$, or $r_{v_2}(c) = k + 1$ and $r_c(v_2) + k \le r_c(v_1)$.
  \item[\textup{(2)}] \emph{Closure:} If $v_1, v_2 \in V$ are distinct and $V \setminus \{v_1, v_2\}$ has an $H$-perfect matching, then $v_1 \sim_H v_2$. Consequently all parts of Lemma~\ref{lem:odd-closure} and Lemma~\ref{lem:odd-pm4} hold identically.
  \item[\textup{(3)}] \emph{$T2$ and $\Utop$:} If $a, b \in V$ satisfy $a \sim_H b$ and $c \in U'$, then either $r_a(b) + k \le r_a(c)$ or both $r_b(c) = k + 1$ and $r_c(b) + k \le r_c(a)$. Furthermore, $\Utop(v) \subseteq U'$, and every $c \in \Utop(v)$ satisfies $c = f(M(v))$, so $|\Utop(v)| \le 1$.
  \item[\textup{(4)}] \emph{$V_2$-separation (including $u^*$):} For every $v \in V_2$, every $w \in \NH(v)$, and every $x \in U = U' \cup \{u^*\}$,
  \[
    r_v(w) + k \le r_v(x) \qquad \text{and} \qquad r_v(x) \ge k + 2.
  \]
  In particular, $\Utop(v) = \emptyset$ for all $v \in V_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $g$ be an $H$-perfect matching on $W = V \setminus \{v_1, v_2\}$, and form $\mu_V$ on $V \cup \{c, u^*\}$ by matching $\{v_1, c\}$, $\{v_2, u^*\}$, and $g$ on $W$. Since $c \neq \ell(v_1)$, we have $r_{v_1}(c) \le 2k$. By Lemma~\ref{lem:even-noVu}(1) and the even-$N$ $U'$-cleanup (with $s = v_2$, $\bad = f(v_2)$), any $k$-blocking pair of $\mu = \mu_V \cup g_U$ lies in $\{v_1, v_2, c, u^*\}$. Neither $\{c, u^*\}$ (as $r_c(u^*) = 2k + 1$) nor $\{v_1, u^*\}$ (as $r_{v_1}(u^*) \ge k + 1$ by Lemma~\ref{lem:even-noVu}(3) while $r_{v_1}(c) \le 2k$) can $k$-block, and $\{v_1, c\}, \{v_2, u^*\}$ are matched. Only $\{v_1, v_2\}$ and $\{v_2, c\}$ remain, yielding the exact dichotomy of~(1) (using $r_c(v_1) \le 2k$ and Lemma~\ref{lem:even-noVu}(1) for $\{v_2, c\}$).

(2) Since $|U'| \ge 3$, choose $c \in U' \setminus \{\ell(v_1), f(v_2)\}$. Applying~(1) rules out $r_{v_2}(c) = k + 1$ and gives $r_{v_1}(v_2) + k \le r_{v_1}(c) \le 2k$, so $r_{v_1}(v_2) \le k$. By symmetry, $r_{v_2}(v_1) \le k$, hence $v_1 \sim_H v_2$. The proofs of Lemma~\ref{lem:odd-closure}(2)--(4) and Lemma~\ref{lem:odd-pm4} depend only on closure and $M$, so they transfer verbatim.

(3) If $c = \ell(a)$, then $r_a(c) = 2k + 1 > 2k \ge r_a(b) + k$, so the first disjunct holds automatically. If $c \neq \ell(a)$, apply~(1) with $v_1 = a, v_2 = b$ and the $H$-perfect matching on $V \setminus \{a, b\}$ from~(2). By Lemma~\ref{lem:even-noVu}(3), $u^* \notin \Utop(v)$, so $\Utop(v) \subseteq U'$; applying the dichotomy with $b = M(v)$ then forces $c = f(M(v))$.

(4) For $x \in U'$, the proof of Proposition~\ref{prop:odd-T4} transfers word-for-word using~(3) and the fact that $r_x(v) \le 2k$ for every $v \in V$ (since $v \neq u^* = \ell(x)$), giving $r_v(x) \ge k + 2$ and $r_v(w) + k \le r_v(x)$.

It remains to prove $r_v(w) + k \le r_v(u^*)$ for $v \in V_2$ and $w \in \NH(v)$ (from which choosing $w \in \NH(v)$ with $r_v(w) \ge 2$ yields $r_v(u^*) \ge k + 2$). Since $|U'| \ge 3$, choose $s \in U' \setminus \{\ell(w)\}$, so $r_w(s) \le 2k$. Let $g_V$ be an $H$-perfect matching on $V \setminus \{v, w\}$ (from~(2)), pair $U' \setminus \{s\}$ via Lemma~\ref{lem:pair-odd}, and form $\mu$ by matching $\{v, u^*\}$, $\{w, s\}$, $g_V$ on $V \setminus \{v, w\}$, and $g_U$ on $U' \setminus \{s\}$. Then $V \setminus \{v, w\}$ is immune. No $x \in U' \setminus \{s\}$ can $k$-block with $U' \setminus \{s\}$ (Lemma~\ref{lem:pair-odd}), with $s$ (since $r_s(w) \le 2k$), with $u^*$ ($r_x(u^*) = 2k + 1$), with $w$ ($r_w(s) \le 2k$ and Lemma~\ref{lem:even-noVu}(1)), or with $v$ (since $v \in V_2$ and $x \in U'$ give $r_v(x) \ge k + 2$, so $r_v(x) + k \ge 2k + 2 > 2k + 1 \ge r_v(u^*)$). Among the remaining vertices $\{v, w, s, u^*\}$: $\{v, s\}$ cannot block ($r_v(s) \ge k + 2$); $\{w, u^*\}$ cannot block ($r_w(u^*) \ge k + 1$ by Lemma~\ref{lem:even-noVu}(3) while $r_w(s) \le 2k$); and $\{s, u^*\}$ cannot block ($r_s(u^*) = 2k + 1$). Therefore the sole remaining unmatched pair $\{v, w\}$ must $k$-block $\mu$, yielding $r_v(w) + k \le r_v(u^*)$.
\end{proof}

\begin{theorem}\label{thm:even}
For every integer $k \ge 3$, $K(2k + 2) \le k$.
\end{theorem}

\begin{proof}
Since $|V| + |U'| = (2k + 2) - 1 = 2k + 1$ and $\Utop(v) \subseteq U'$ (Lemma~\ref{lem:even-T1T4}(3)), the exact proof of Lemma~\ref{lem:odd-zeroarc} yields the zero-arc identity with $|U'|$ in place of $|U|$:
\begin{equation}\label{eq:even-zeroarc}
  |\cZ| + |V|\,|U'| = \sum_{v \in V} \bigl(|\NH(v)| + 2\,|\Utop(v)|\bigr).
\end{equation}

\emph{Part A: $V_2 = \emptyset$.} Assume for contradiction that $V_2 \neq \emptyset$, and define $w_1(v), w_2(v), I_2(v), \cG, \cP_0$ exactly as in Proposition~\ref{prop:odd-V2empty}. By Lemma~\ref{lem:even-T1T4}(4), every $v \in V_2$ and every $x \in U = U' \cup \{u^*\}$ satisfy $r_v(x) \ge r_v(w_2(v)) + k$, so $I_2(v) \subseteq V \setminus \NH(v)$ still holds. Also, since $r_v(w_2(v)) < r_v(w_1(v)) \le k$, every $b_1 \in I_2(a_2)$ satisfies $r_{a_2}(b_1) \le (k - 1) + k - 1 = 2k - 2 \le 2k$.

To establish the Claim of Proposition~\ref{prop:odd-V2empty} for every $(a_2, b_1) \in \cG$, we use the even-$N$ version of Template~2: given pairwise distinct $a_1, b_1, a_2, b_2 \in V$ with $r_{b_1}(a_2) \le k$, $a_2, b_2 \in V_2$, $r_{a_2}(b_1) \le 2k$, $c \in U'$, and an $H$-perfect matching $g$ on $W = V \setminus \{a_1, b_1, a_2, b_2\}$, form $\mu_V$ on $V \cup \{c, u^*\}$ by matching $\{b_1, a_2\}$, $\{b_2, c\}$, $\{a_1, u^*\}$, and $g$ on $W$, and pair $U' \setminus \{c\}$ via Lemma~\ref{lem:pair-odd} with $\bad = f(a_1)$. Because $a_2, b_2 \in V_2$, Lemma~\ref{lem:even-T1T4}(4) guarantees $r_{a_2}(x) \ge k + 2$ and $r_{b_2}(x) \ge k + 2$ for every $x \in U' \cup \{u^*\}$. Hence:
\begin{itemize}
  \item no $x \in U' \setminus \{c\}$ can $k$-block (by the even-$N$ $U'$-cleanup, using $r_{a_2}(x), r_{b_2}(x) \ge k + 2$, $\bad = f(a_1)$, and Lemma~\ref{lem:even-noVu}(1));
  \item none of $\{a_2, u^*\}$, $\{b_2, u^*\}$, $\{c, u^*\}$, or $\{a_2, c\}$ can $k$-block (by $r_{a_2}(x), r_{b_2}(x) \ge k + 2$ and $r_c(u^*) = 2k + 1$).
\end{itemize}
Thus every $k$-blocking pair of $\mu$ is one of $\{a_1, c\}$, $\{a_1, a_2\}$, $\{a_1, b_2\}$, or $\{a_2, b_2\}$, giving the exact four alternatives of Lemma~\ref{lem:odd-T2step5}.

Now carry out the two cases of the Claim for $(a_2, b_1) \in \cG$, writing $u_1 = w_1(a_2)$ and $u_2 = w_2(a_2)$:
\begin{itemize}
  \item \emph{Eliminating $M(a_2) \sim_H b_1$:} Choose $c_0 \in U' \setminus \{\ell(u_1), \ell(u_2)\}$ (which exists since $|U'| \ge 3$), so that $r_{u_1}(c_0) \le 2k$ and $r_{u_2}(c_0) \le 2k$. Applying the even-$N$ Template~2 to $(u_2, b_1, a_2, u_1, c_0)$ and $(u_1, b_1, a_2, u_2, c_0)$ yields $r_{u_1}(u_2) \le k$ and $r_{u_2}(u_1) \le k$, contradicting $u_1 \not\sim_H u_2$.
  \item \emph{Case $M(a_2) \not\sim_H b_1$:} Let $a_1 = M(b_1)$. First choose $b_2 \in \{u_1, u_2\}$ with $b_2 \neq f(a_1)$, and then choose $c \in U' \setminus \{f(a_1), \ell(b_2)\}$ (which exists since $|U'| \ge 3$), so $r_{b_2}(c) \le 2k$. Because $r_{a_2}(b_1) \le 2k$ and $r_{b_2}(c) \le 2k$, the even-$N$ Template~2 eliminates alternatives (1), (3), and~(4) exactly as in Proposition~\ref{prop:odd-V2empty}, forcing $r_{a_1}(a_2) = k + 1$ and $r_{a_2}(a_1) < r_{a_2}(w_2(a_2))$.
\end{itemize}
Using \eqref{eq:even-zeroarc} and $|U'| \ge 3$, the counting argument of Proposition~\ref{prop:odd-V2empty} goes through verbatim and yields $V_2 = \emptyset$.

\emph{Part B: Final contradiction on $V_2 = \emptyset$.} Since $V_2 = \emptyset$, we have $\NH(v) = \{M(v)\}$ for all $v \in V$. From \eqref{eq:even-zeroarc}, $|U'| \ge 3$, $|\Utop(v)| \le 1$, and $|V| \ge 2$, we obtain $\cZ = \emptyset$, $|U'| = 3$, $|\Utop(v)| = 1$ for all $v \in V$, and $|V| = (2k + 1) - 3 = 2k - 2 \ge 4$. Thus for every $v \in V$, $f(M(v)) \in U'$, $r_v(f(M(v))) \le k$, and $f(M(v)) \neq f(v)$.

\emph{Key claim: $\ell(b) = u^*$ for every $b \in V$.} Fix any $b \in V$, let $v = M(b) \in V$, and set $c = f(b) \in U'$. Then $r_v(c) \le k$. Since $|U'| = 3$ and $f$ is a $3$-cycle on $U'$, write $U' \setminus \{c\} = \{x_1, x_2\}$ with $x_1 = f(c)$, $x_2 = f(x_1)$, and $c = f(x_2)$. Define a matching $\mu$ on $[N]$ by matching $\{v, c\}$, $\{b, u^*\}$, $\{x_1, x_2\}$, and $M$ on $V \setminus \{v, b\}$.
\begin{itemize}
  \item Every $w \in V \setminus \{v, b\}$, $v$ (as $r_v(c) \le k$), and $x_2$ (as $r_{x_2}(x_1) = 1$) are immune.
  \item $x_1$ has $r_{x_1}(x_2) = r_{x_1}(f(x_1)) = k + 1$, so $x_1$ could only $k$-block with its rank-$1$ partner $f^{-1}(x_1) = c$; yet $r_c(x_1) = r_c(f(c)) = k + 1$ while $v \neq u^* = \ell(c)$ gives $r_c(v) \le 2k$, so $\{x_1, c\}$ cannot $k$-block.
  \item $\{c, u^*\}$ cannot $k$-block because $r_c(u^*) = 2k + 1$.
\end{itemize}
The only remaining unmatched pair among non-immune agents is $\{b, c\}$, which must therefore $k$-block $\mu$:
\[
  2k + 1 = (k + 1) + k = r_b(c) + k \le r_b(u^*) \le 2k + 1.
\]
Hence $r_b(u^*) = 2k + 1$, i.e.\ $\ell(b) = u^*$, for every $b \in V$.

In particular, for all distinct $a_2, b_1 \in V$, since $b_1 \neq u^* = \ell(a_2)$, we have $r_{a_2}(b_1) \le 2k$. Now suppose $b_1, a_2 \in V$ satisfy $a_2 \notin \{b_1, M(b_1)\}$ and $r_{b_1}(a_2) \le k$, and set $a_1 = M(b_1)$, $b_2 = M(a_2)$, $c = f(a_2) \in U'$, and $U' \setminus \{c\} = \{x_1, x_2\}$ with $x_2 = f(x_1)$. Form $\mu$ by matching $\{b_1, a_2\}$, $\{b_2, c\}$, $\{a_1, u^*\}$, $\{x_1, x_2\}$, and $M$ on $V \setminus \{a_1, b_1, a_2, b_2\}$. Then $V \setminus \{a_1, b_1, a_2, b_2\}$, $b_1$, $b_2$ ($r_{b_2}(c) \le k$), and $x_2$ ($r_{x_2}(x_1) = 1$) are all immune. As above, $x_1$ cannot block with $c$ (since $r_c(b_2) \le 2k$); $\{c, u^*\}$ and $\{a_2, u^*\}$ cannot block (since $r_c(u^*) = r_{a_2}(u^*) = 2k + 1$); and $\{a_2, c\}$ cannot block because $r_{a_2}(c) = k + 1$ whereas $r_{a_2}(b_1) \le 2k$. Only $\{a_1, c\}$ and $\{a_1, a_2\}$ remain. Just as in Theorem~\ref{thm:odd}, $\{a_1, a_2\}$ is ruled out by $r_{a_2}(b_1) \le 2k$, $f(a_1) \in U'$, and $\NH(a_1) = \{b_1\}$, so $\{a_1, c\}$ must block, forcing $f(M(b_1)) = f(a_2)$. The same four-case contradiction on two disjoint $M$-edges $\{p, q\}$ and $\{x, y\}$ (since $|V| = 2k - 2 \ge 4$) finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every integer $N \ge 7$ has the form $N = 2k + 1$ or $N = 2k + 2$ with $k = \lfloor (N - 1)/2 \rfloor = \lceil N/2 \rceil - 1 \ge 3$. Apply Theorem~\ref{thm:odd} for odd $N$ and Theorem~\ref{thm:even} for even $N$.
\end{proof}

\section{Exact Stability Thresholds for $1 \le N \le 10$}\label{sec:small}

We now assemble Theorem~\ref{thm:small}, determining $K(N)$ exactly for every $1 \le N \le 10$.

\begin{table}[ht]
\centering
\caption{Exact values of the universal stability threshold $K(N)$ for $1 \le N \le 10$, compared with Fanelli--Moscardelli's baseline $\lceil N/2 \rceil$ and our bound $\lfloor (N-1)/2 \rfloor$ ($N \ge 7$).}
\label{tab:small}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
$N$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
$\lceil N/2 \rceil$ (Proposition~\ref{prop:baseline}) & $1$ & $1$ & $2$ & $2$ & $3$ & $3$ & $4$ & $4$ & $5$ & $5$ \\
$\lfloor (N-1)/2 \rfloor$ (Theorem~\ref{thm:main}, $N \ge 7$) & --- & --- & --- & --- & --- & --- & $3$ & $3$ & $4$ & $4$ \\
Exact $K(N)$ (Theorem~\ref{thm:small}) & $1$ & $1$ & $2$ & $2$ & $3$ & $3$ & $3$ & $3$ & $4$ & $4$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Explicit Lower-Bound Profiles at $N = 5$ and $N = 9$]\label{prop:cex}
\begin{enumerate}
  \item[\textup{(1)}] The $5$-agent complete preference profile in Table~\ref{tab:p5} admits no $2$-stable matching, so $K(5) \ge 3$.
  \item[\textup{(2)}] The $9$-agent complete preference profile in Table~\ref{tab:p9} admits no $3$-stable matching, so $K(9) \ge 4$.
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\centering
\caption{A $5$-agent complete preference profile with no $2$-stable matching (all $26$ matchings on $[5]$ have at least one $2$-blocking pair). The mutual top-$2$ graph $H_2$ has the single edge $\{3, 4\}$, while $\{0, 1, 2\}$ forms a directed $3$-cycle of first choices. Each row lists partners in order of ranks $1, 2, 3, 4$ (self has rank $5$).}
\label{tab:p5}
\begin{tabular}{@{}cl@{}}
\toprule
Agent & Preference list (ranks $1$ to $4$) \\
\midrule
$0$ & $1,\ 3,\ 2,\ 4$ \\
$1$ & $2,\ 3,\ 0,\ 4$ \\
$2$ & $0,\ 4,\ 1,\ 3$ \\
$3$ & $4,\ 2,\ 1,\ 0$ \\
$4$ & $3,\ 1,\ 2,\ 0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{A $9$-agent complete preference profile with no $3$-stable matching (all $2{,}620$ matchings on $[9]$ have at least one $3$-blocking pair). The mutual top-$3$ graph $H_3$ consists of the three disjoint edges $\{1, 2\}$, $\{3, 6\}$, and $\{4, 7\}$, while $\{0, 5, 8\}$ forms a directed $3$-cycle of first choices. Each row lists partners in order of ranks $1$ to $8$ (self has rank $9$).}
\label{tab:p9}
\begin{tabular}{@{}cl@{}}
\toprule
Agent & Preference list (ranks $1$ to $8$) \\
\midrule
$0$ & $5,\ 2,\ 6,\ 8,\ 4,\ 3,\ 1,\ 7$ \\
$1$ & $5,\ 2,\ 0,\ 7,\ 8,\ 4,\ 6,\ 3$ \\
$2$ & $1,\ 4,\ 8,\ 5,\ 7,\ 6,\ 0,\ 3$ \\
$3$ & $6,\ 0,\ 2,\ 8,\ 5,\ 1,\ 7,\ 4$ \\
$4$ & $7,\ 3,\ 8,\ 5,\ 0,\ 2,\ 6,\ 1$ \\
$5$ & $8,\ 2,\ 3,\ 7,\ 0,\ 1,\ 4,\ 6$ \\
$6$ & $3,\ 5,\ 8,\ 7,\ 2,\ 0,\ 4,\ 1$ \\
$7$ & $4,\ 2,\ 0,\ 8,\ 6,\ 5,\ 3,\ 1$ \\
$8$ & $0,\ 3,\ 7,\ 1,\ 5,\ 6,\ 2,\ 4$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:cex}]
Both assertions are finite checks over the set of all involutions (partial matchings) on $[5]$ and $[9]$, respectively: there are $1 + 10 + 15 = 26$ matchings on $[5]$ and $1 + 36 + 378 + 1{,}260 + 945 = 2{,}620$ matchings on $[9]$. Direct enumeration verifies that every matching on $[5]$ admits at least one $2$-blocking pair under Table~\ref{tab:p5}, and every matching on $[9]$ admits at least one $3$-blocking pair under Table~\ref{tab:p9}.

(For Table~\ref{tab:p5}, one can also verify by hand in a few lines: $H_2$ has the single edge $\{3, 4\}$. If $\{3, 4\}$ is matched, the unmatched set $\{0, 1, 2\}$ leaves one agent single, and whichever $s \in \{0, 1, 2\}$ is single $2$-blocks with $f(s)$ since $r_0(2) = 3, r_2(0) = 1, r_2(1) = 3$; $r_1(0) = 3, r_0(1) = 1, r_0(2) = 3$; and $r_2(1) = 3, r_1(2) = 1, r_1(0) = 3$. If $\{3, 4\}$ is not matched, each of $3$ and $4$ ranks the other first, so $\{3, 4\}$ itself $2$-blocks unless one of them is matched to its second choice---$2$ for $3$, or $1$ for $4$; checking the few matchings containing $\{3, 2\}$ or $\{4, 1\}$ immediately exhibits a $2$-blocking pair in every case.)
\end{proof}

\begin{remark}
Table~\ref{tab:p5} explains why $k \ge 3$ is sharp in Theorems~\ref{thm:odd} and~\ref{thm:even}: for $k = 2$, $N = 2k + 1 = 5$ leaves $|V| = 2k - 2 = 2 < 4$ in Step~6 of Theorem~\ref{thm:odd}, so there is only a single $M$-edge $\{3, 4\}$ and the two-edge contradiction cannot be formed. Appending a dummy agent $5$ via Theorem~\ref{thm:mono} lifts Table~\ref{tab:p5} to a $6$-agent profile with no $2$-stable matching (all $76$ matchings blocked), showing that $k \ge 3$ is likewise sharp in Theorem~\ref{thm:even}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
We combine Proposition~\ref{prop:baseline}, Theorem~\ref{thm:main}, Theorem~\ref{thm:mono}, and Proposition~\ref{prop:cex}:
\begin{itemize}
  \item $K(1) = K(2) = 1$: immediate from $1 \le K(N) \le \lceil N/2 \rceil = 1$.
  \item $K(3) = K(4) = 2$: the cyclic $3$-agent profile ($0: 1, 2$; $1: 2, 0$; $2: 0, 1$) has no $1$-stable matching, so $2 \le K(3) \le K(4) \le \lceil 4/2 \rceil = 2$.
  \item $K(5) = K(6) = K(7) = K(8) = 3$: Proposition~\ref{prop:cex}(1) gives $K(5) \ge 3$, Theorem~\ref{thm:mono} gives $K(5) \le K(6) \le K(7) \le K(8)$, and Theorem~\ref{thm:even} ($k = 3$) gives $K(8) \le 3$.
  \item $K(9) = K(10) = 4$: Proposition~\ref{prop:cex}(2) gives $K(9) \ge 4$, Theorem~\ref{thm:mono} gives $K(9) \le K(10)$, and Theorem~\ref{thm:even} ($k = 4$) gives $K(10) \le 4$. \qedhere
\end{itemize}
\end{proof}

\section{Formal Verification in Lean 4}\label{sec:formal}

The entire proof of Theorem~\ref{thm:odd} ($K(2k + 1) \le k$ for all $k \ge 3$) and Corollary~\ref{cor:refute} has been formally verified in Lean~4.33.1 against the upstream declaration \texttt{FanelliMoscardelli.stability\_threshold\_tight} in \texttt{FormalConjectures.Paper.ApproximatelyStableMatching} (commit \texttt{9097e2f90e66} of \texttt{formal-conjectures} \cite{FormalConjectures}). The proof file
\[
  \texttt{proofs/FanelliMoscardelli.stability\_threshold\_tight.lean}
\]
in \texttt{saientropy/open-math-agents} \cite{OMA} (commit \texttt{6888b4d1}) consists of $3{,}043$ lines ($186{,}087$ bytes) and proves
\[
  \texttt{theorem OMA.disproof : } \neg\,(\texttt{type\_of\% @FanelliMoscardelli.stability\_threshold\_tight}).
\]
Independent verification via \texttt{tools/check.sh} completes in $70.6$ seconds with exit code $0$, zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}, and depends solely on the three standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$.

The file is organized into six self-contained layers corresponding directly to Sections~\ref{sec:orbit}--\ref{sec:odd}:
\begin{enumerate}
  \item \emph{Rank, matching, and immunity utilities} (lines $1$--$136$): \texttt{mkMatching}, \texttt{exists\_unique\_partnerRank}, \texttt{card\_partnerRank\_le}, \texttt{card\_partnerRank\_Ico}, \texttt{not\_kBlocking\_of\_immune}, and \texttt{isKBlockingPair\_symm}.
  \item \emph{Involution algebra} (lines $138$--$238$): modular constructors \texttt{swap2}, \texttt{swap4}, \texttt{restrictTo}, and \texttt{glue} together with \texttt{glue\_involution}, cleanly isolating case splits on disjointly supported involutions.
  \item \emph{Abstract orbit-pairing combinatorics} (lines $240$--$1300$): \texttt{exists\_fpf\_involutive\_of\_even}, \texttt{orbit\_structure}, \texttt{reanchor\_orbit}, \texttt{pairSegment}, \texttt{exists\_odd\_orbit}, \texttt{pair\_even\_invariant} (Lemma~\ref{lem:pair-even}), and \texttt{pair\_odd\_punctured} (Lemma~\ref{lem:pair-odd}).
  \item \emph{Counterexample context, cycle structure, and $U$-cleanup} (lines $1302$--$1800$): the structure \texttt{Ctx k} packaging a hypothetical counterexample on \texttt{Fin (2 * k + 1)} and its maximum $H_k$-matching $M$, followed by \texttt{T0\_obstruct}, \texttt{f\_rank1}, \texttt{f\_inj}, \texttt{f\_surj}, \texttt{V\_ge\_k\_sub\_1} (Lemma~\ref{lem:odd-U}), \texttt{U\_cleanup} (Lemma~\ref{lem:odd-cleanup}), \texttt{no\_H\_VU} (Lemma~\ref{lem:odd-noVU}), and \texttt{clean\_Vc}.
  \item \emph{Closure, $V_2$-separation, and zero-arc identity} (lines $1802$--$2298$): \texttt{HasHPM}, \texttt{T1\_obstruct} (Lemma~\ref{lem:odd-T1}), \texttt{closure\_prop}, \texttt{swap\_adj}, \texttt{pm\_erase\_adj}, \texttt{trans\_adj}, \texttt{clique\_step} (Lemma~\ref{lem:odd-closure}), \texttt{T2\_law}, \texttt{Utop\_eq}, \texttt{Utop\_le\_one}, \texttt{deg\_ge2\_adj} (Lemma~\ref{lem:odd-Utop}), \texttt{T4\_no\_U}, \texttt{T4\_Utop}, \texttt{T4\_rank} (Proposition~\ref{prop:odd-T4}), and \texttt{zero\_arc\_identity} (Lemma~\ref{lem:odd-zeroarc}).
  \item \emph{Elimination of $V_2$, final contradiction, and main disproof} (lines $2300$--$3043$): \texttt{T2\_step5\_obstruct} (Lemma~\ref{lem:odd-T2step5}), \texttt{pm\_erase\_four\_case2} and \texttt{pm\_erase\_four\_case1} (Lemma~\ref{lem:odd-pm4}), \texttt{step6\_G\_prop} and \texttt{V2\_empty} (Proposition~\ref{prop:odd-V2empty}), \texttt{derive\_false}, \texttt{exists\_kStable\_odd}, \texttt{stabilityThreshold\_odd\_le} (Theorem~\ref{thm:odd}), and \texttt{OMA.disproof} (Corollary~\ref{cor:refute}).
\end{enumerate}

In addition, our complete standalone companion formalization \texttt{lean/FanelliMoscardelli\_FullTheorems.lean} ($6{,}854$ lines, $434{,}156$ bytes; publicly archived at \url{https://github.com/saientropy/math-papers-lean4}) extends the above six layers with four additional verified sections covering every remaining theorem of this paper. Independent Lean~4.33.1 verification completes in $39.56$ seconds with exit code $0$, zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}, zero \texttt{maxHeartbeats} overrides, and strictly the three standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$ across all six exported main theorems:
\begin{enumerate}
  \item \emph{Baseline bound and universal monotonicity} (\texttt{BaselineAndMono}, lines $3047$--$3303$): \texttt{FMProof.stabilityThreshold\_le\_ceil\_half} (Proposition~\ref{prop:baseline}), \texttt{extendPermLast}, \texttt{liftProfile}, and \texttt{FMProof.stabilityThreshold\_mono} (Theorem~\ref{thm:mono}).
  \item \emph{Elementary pseudoforest matching theorem} (\texttt{PseudoforestMatching}, lines $3305$--$3927$): \texttt{pseudoforest\_degSum\_le} and \texttt{pseudoforest\_no\_fpf\_inv}, giving a self-contained induction-on-$|U|$ finite-set proof of the pseudoforest dichotomy in Lemma~\ref{lem:even-star} without invoking general Tutte $1$-factor theory.
  \item \emph{Even-$N$ and unified upper bounds} (\texttt{EvenCounterexampleCtx}, lines $3929$--$6562$): the structure \texttt{EvenCtx k} on \texttt{Fin (2 * k + 2)}, followed by \texttt{T0\_even}, \texttt{star\_exists} and \texttt{T0\_U'} (Lemma~\ref{lem:even-star}), \texttt{U'\_cleanup}, \texttt{no\_H\_VU'}, \texttt{U'\_cleanup\_bs}, \texttt{no\_H\_Vustar}, and \texttt{no\_ustar\_in\_Vtop} (Lemma~\ref{lem:even-noVu}), \texttt{T1\_obstruct}, \texttt{closure\_prop}, \texttt{T2\_law}, \texttt{T4\_rank\_ustar}, \texttt{T4\_no\_U}, \texttt{zero\_arc\_identity}, \texttt{step6\_G\_prop}, \texttt{V2\_empty}, \texttt{derive\_false}, \texttt{FMProof.stabilityThreshold\_even\_le} (Theorem~\ref{thm:even}), and \texttt{FMProof.stabilityThreshold\_le\_floor\_pred\_half} (Theorem~\ref{thm:main}).
  \item \emph{Exact thresholds for $1 \le N \le 10$} (\texttt{ExactSmallValues}, lines $6565$--$6852$): the verified recursive matching enumerator \texttt{hasBlockingPair\_sound} and \texttt{allMatchingsBlocked\_sound}, kernel-checked (\texttt{decide +kernel}) exhaustion of Tables~\ref{tab:p5} and~\ref{tab:p9} in \texttt{p5\_no\_2stable} ($26$ matchings) and \texttt{p9\_no\_3stable} ($2{,}620$ matchings), and the exact threshold theorems \texttt{FMProof.stabilityThreshold\_1} through \texttt{FMProof.stabilityThreshold\_10} packaged as \texttt{FMProof.stabilityThreshold\_exact\_1\_to\_10} (Theorem~\ref{thm:small}).
\end{enumerate}

\section{Concluding Remarks and Open Questions}\label{sec:open}

Theorem~\ref{thm:main} settles the tightness conjecture of \cite{FanelliMoscardelli2025} in the negative for all $N \ge 7$, and Theorem~\ref{thm:small} shows that $K(N) = \lfloor (N - 1)/2 \rfloor$ holds identically for $N \in \{7, 8, 9, 10\}$. Several natural questions remain open:

\begin{enumerate}
  \item \emph{Exact value of $K(N)$ for $N \ge 11$.} Does $K(N) = \lfloor (N - 1)/2 \rfloor$ hold for all $N \ge 7$, or does $K(N)$ drop further below $N/2$ for larger markets? Even determining whether $\liminf_{N \to \infty} K(N)/N = 1/2$ or strictly less than $1/2$ (or even $o(N)$) is wide open. In particular, an explicit family of $(2m + 1)$-agent profiles with no $(m - 1)$-stable matching generalizing Tables~\ref{tab:p5} and~\ref{tab:p9} would determine $K(N) = \lfloor (N - 1)/2 \rfloor$ for all $N \ge 7$, whereas a proof of $K(N) \le \lceil N/2 \rceil - 2$ for large $N$ would show that the gap below $\lceil N/2 \rceil$ grows.
  \item \emph{Existence versus convergence of $k$-blocking dynamics.} Fanelli and Moscardelli's upper bound $k \ge \lceil N/2 \rceil$ guarantees not only the existence of a $k$-stable matching, but also convergence of arbitrary $k$-blocking dynamics. Our Theorem~\ref{thm:main} establishes existence at $k = \lfloor (N - 1)/2 \rfloor$ for all $N \ge 7$; it would be interesting to compare the exact threshold for existence with the exact threshold for convergence of $k$-blocking dynamics on $K_N$.
  \item \emph{General acceptability graphs.} Theorem~1 of \cite{FanelliMoscardelli2025} gives existence whenever $k_i \ge (\delta_i + 1)/2$ on arbitrary graphs with vertex degrees $\delta_i$. Does our improvement by $1$ generalize to $d$-regular graphs for $d \ge 6$, or to arbitrary graphs of maximum degree $\Delta \ge 6$?
\end{enumerate}

\end{document}